\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=27mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Cardinality-separated subset sums modulo a prime},
 pdfauthor={Guoqing Wang and Wenkai Yang},pdfkeywords={restricted sumsets, admissible sets, Farey fractions}}
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\F}{C_p}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\dist}[1]{\left\lVert#1\right\rVert_p}
\newcommand{\sset}{\mathcal S}
\DeclareMathOperator{\diam}{diam}
\allowdisplaybreaks[2]
\title[Subset sums modulo a prime]{Cardinality-separated subset sums modulo a prime}
\author{Guoqing Wang}
\address{School of Mathematical Sciences\newline
Tiangong University\newline
Tianjin 300387, P.R. China}
\email{\href{mailto:gqwang1979@aliyun.com}{gqwang1979@aliyun.com}}
\author{Wenkai Yang}
\address{Center for Combinatorics\newline
Nankai University\newline
Tianjin 300071, P.R. China}
\email{\href{mailto:9820250116@nankai.edu.cn}{9820250116@nankai.edu.cn}}


\begin{document}

\begin{abstract}
For a prime $p$, let $f(p)$ be the maximum size of a set of residues modulo $p$ in which subsets with equal sums have equal cardinalities, the empty sum being zero.
In 1971 Erd\H os and Straus proved that $f(p)\asymp p^{1/3}$ and conjectured that $f(p)\sim(4p)^{1/3}$ and that consecutive residues attain the maximum.
Let $T=(4\sqrt2\,p)^{1/3}$.
We prove that $f(p)=T+O(1)$.
For all sufficiently large primes, consecutive residues attain the maximum and $f(p)\in\{\lfloor T\rfloor-1,\lfloor T\rfloor\}$.
We determine the relative frequencies of these values and the limiting distribution of $T-f(p)$ over the primes.
We also estimate the number of extremal sets and how far they can be from an arithmetic progression.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}\label{sec:intro}
Let $p$ be a prime and let $\F=\Z/p\Z$ be the additive group of residues modulo $p$.
For $S\subseteq\F$ and integers $0\le j\le |S|$ let $\Sigma_j(S)=\{\sum_{x\in B}x:B\subseteq S,\ |B|=j\}$, with $\Sigma_0(S)=\{0\}$.
We call $S$ \emph{admissible} if subsets of $S$ with equal sums have equal cardinalities, or equivalently if the sets $\Sigma_j(S)$ are pairwise disjoint.
Let $f(p)$ be the maximum size of an admissible set and $P(p)$ the corresponding maximum for consecutive residues.
Dividing by the nonzero common difference preserves admissibility, so $P(p)$ is also the maximum length of an admissible arithmetic progression.

In 1962 Erd\H os \cite[p.~34]{E} studied admissibility for sets of positive integers, with sums in $\Z$.
Straus \cite{Straus} introduced the name \emph{admissibility} in 1966 and proved that the maximum size of an admissible subset of $\{1,\ldots,n\}$ has order $\sqrt n$ (see also \cite[p.~141]{DF}).
In 1999 Deshouillers and Freiman \cite[Theorem~1]{DF} proved Erd\H os's conjecture that for all sufficiently large $n$ an interval ending at $n$ attains this maximum.
Wang and Yang \cite[Theorem~1.5]{WY} extended this result to all sufficiently large $n$ and every integer $1\le h\le n$ when each sum may be represented by subsets of up to $h$ distinct cardinalities.

The problem modulo a prime was posed at Stony Brook in 1969 \cite[pp.~635, 646]{ES}.
In 1971 Erd\H os and Straus \cite[p.~636 and Theorem~1.7]{ES} proved that
\[
 (4p)^{1/3}+o(p^{1/3})\le P(p)\le f(p)\le(288p)^{1/3}+o(p^{1/3})
\]
as $p\to\infty$ through the primes.
For the lower bound they used an admissible interval of positive integers with total sum below $p$, so all subset sums lie between $0$ and $p-1$.
They conjectured that $f(p)\sim(4p)^{1/3}$ and that consecutive residues in a prescribed interval attain $f(p)$ \cite[Conjecture~1.1]{ES}.

Erd\H os and Straus \cite[Conjecture~1.2 and Corollary~1.3]{ES} deduced $f(p)\le(6p)^{1/3}+o(p^{1/3})$ assuming that arithmetic progressions minimize each $|\Sigma_j(S)|$ among sets of size $n$.
In 1994 Dias da Silva and Hamidoune \cite[Theorem~4.1]{DH} proved the sharp bound $|\Sigma_j(S)|\ge\min\{p,j(n-j)+1\}$, attained by progressions.
For admissible $S$ of size $n\ge1$, disjointness yields $n^3+5n+6\le6p$ (see \eqref{baseline}).

The sizes $|\Sigma_j(S)|$ do not determine admissibility.
If $S$ is admissible and $s\in S$, the translate $S-s$ satisfies $\Sigma_j(S-s)=\Sigma_j(S)-js$, but $\varnothing$ and $\{0\}$ in $S-s$ have equal sums.
The bounds leave open both the leading constant in $f(p)$ and whether $f(p)=P(p)$ for all sufficiently large primes.
Let $T=(4\sqrt2\,p)^{1/3}$ and $N=\lfloor T\rfloor$.

\begin{theorem}\label{main}
For every prime $p$ with $N\ge256000^2$ we have
\[
 f(p)=P(p)\in\{N-1,N\}.
\]
In particular, $f(p)=(4\sqrt2\,p)^{1/3}+O(1)$ as $p\to\infty$ through the primes.
\end{theorem}

The lower bound $P(p)\ge N-1$ disproves the asymptotic formula in \cite[Conjecture~1.1]{ES}.
For $N\ge256000^2$, the progression criterion \eqref{test} determines whether $f(p)=N$.
Example~\ref{smallprime} shows that $P(p)<f(p)$ is possible for small primes.

Let $\mathcal M(p)$ denote the family of \emph{extremal sets}, that is, all admissible sets of size $f(p)$, with distinct dilates counted separately.
By Theorem~\ref{main}, $\mathcal M(p)$ contains an arithmetic progression for every sufficiently large prime $p$.
For the inverse problem we estimate $|\mathcal M(p)|$ and how far an extremal set can be from an arithmetic progression.
Let $D(p)=\max_{S\in\mathcal M(p)}\min_A |S\setminus A|$, where $A$ ranges over all arithmetic progressions of length $f(p)$ in $\F$, admissible or not.

The estimates for $f(p)$ and $D(p)$ involve the same correction to $T$.
For $x\in\R$ let $\operatorname{frac}(x)=x-\lfloor x\rfloor$ and let
\begin{equation}\label{rounded}
 T_0=T-\frac{\min\{\operatorname{frac}(\sqrt2\,T),\,2-2\operatorname{frac}(\sqrt2\,T)\}}{4\sqrt2}.
\end{equation}

\begin{theorem}\label{extreme}
There is an absolute constant $c>0$ such that for every sufficiently large prime $p$,
\[
 T_0-1-cT^{-1/100}< f(p)\le T_0+cT^{-1/2}.
\]
Moreover, as $p\to\infty$ through the primes,
\[
 \frac{2D(p)^2}{f(p)}=T_0-f(p)+O(T^{-1/100}),\qquad
 \log|\mathcal M(p)|=\frac{2\pi}{\sqrt3}D(p)+O(T^{99/200}).
\]
\end{theorem}

For sufficiently large primes, Theorem~\ref{extreme} yields $f(p)=\lfloor T_0\rfloor$ unless $T_0$ is within $cT^{-1/100}$ of an integer.
By Theorem~\ref{main}, for $N\ge256000^2$ we have $f(p)=N-1$ if and only if $T-f(p)\ge1$.
For $x\ge2$ we assign equal probability to each prime $p\le x$.
The relative density of a set of primes is its limiting probability as $x\to\infty$, if it exists.

\begin{corollary}\label{distribution}
Let $U$ be uniform on $[0,1]$ and $V$ uniform on $[0,1/(6\sqrt2)]$, with $U$ and $V$ independent.
Then $(T-f(p),2D(p)^2/f(p))$ converges in distribution to $(U+V,U)$ as $x\to\infty$.
The primes with $f(p)=N-1$ have relative density $1/(12\sqrt2)$ and those with $f(p)=N$ have relative density $1-1/(12\sqrt2)$.
Furthermore,
\[
 \liminf_{p\to\infty}(T-f(p))=0,\qquad
 \limsup_{p\to\infty}(T-f(p))=1+\frac{1}{6\sqrt2}.
\]
\end{corollary}

By Theorem~\ref{extreme} and Corollary~\ref{distribution}, the proportion of arithmetic progressions in $\mathcal M(p)$ tends to zero along a set of primes of relative density one (see Section~\ref{sec:extreme}).

Section~\ref{sec:ap} proves $N-1\le P(p)\le N$ by an interval construction and Farey fractions.
The gap estimates in Sections~\ref{sec:lift} and~\ref{sec:sep} yield $f(p)\le N$ for $N\ge127$ and reduce Theorem~\ref{main} to the construction in Section~\ref{sec:centers}.
In Section~\ref{sec:extreme} we construct admissible perturbations of progressions using bilinear Kloosterman sums and count them by integer partitions.
The gap estimates yield the upper bound for $|\mathcal M(p)|$.

\section{Restricted sums and arithmetic progressions}\label{sec:ap}
The bound of Dias da Silva and Hamidoune \cite[Theorem~4.1]{DH} also appears in \cite[Proposition~5.1(2)]{GHS}.

\begin{lemma}\label{dh}
If $S\subseteq\F$ has size $n\ge1$, then $|\Sigma_j(S)|\ge\min\{p,j(n-j)+1\}$ for every integer $1\le j\le n$.
\end{lemma}

For $S\subseteq\F$ of size $n$ let $F(S)=\sum_{j=0}^n|\Sigma_j(S)|$ and $F_0(n)=\sum_{j=0}^n(j(n-j)+1)=(n^3+5n+6)/6$.
If $S$ is admissible and $n\ge1$, disjointness of the $n+1$ nonempty sets $\Sigma_j(S)$ implies $|\Sigma_j(S)|<p$ for each $j$.
Thus Lemma~\ref{dh} for $j\ge1$ and $\Sigma_0(S)=\{0\}$ yield
\begin{equation}\label{baseline}
 p\ge F(S)\ge F_0(n).
\end{equation}

For $A,B\subseteq\F$ let $A\pm B=\{a\pm b:a\in A,\ b\in B\}$.
For $x\in\F$ let $r_{A,B}(x)$ count the pairs $(a,b)\in A\times B$ with $a+b=x$.
Pollard \cite{Pollard} proved the following inequality (see also \cite[Theorem~2]{NOOS}).

\begin{lemma}\label{pollard}
For nonempty $A,B\subseteq\F$ and integers $1\le t\le\min\{|A|,|B|\}$,
\[
 \sum_{x\in\F}\min\{t,r_{A,B}(x)\}\ge t\min\{p,|A|+|B|-t\}.
\]
\end{lemma}

For $t=1$ the sum in Lemma~\ref{pollard} is $|A+B|$, yielding the Cauchy--Davenport theorem.

\begin{corollary}\label{cd}
If $A,B$ are nonempty subsets of $\F$, then $|A+B|\ge\min\{p,|A|+|B|-1\}$.
\end{corollary}

We also need the following theorem of Lev and Shkredov \cite[Theorem~3]{LS}.

\begin{lemma}\label{ls}
Let $A\subseteq\F$ with $0<|A|<0.0045p$ and $|A-A|<2.6|A|-3$.
Then $A$ is contained in an arithmetic progression of length at most $|A-A|-|A|+1$.
\end{lemma}

For $x\in\R$ let $\dist{x}=\min_{k\in\Z}|x-kp|$.
For integers $1\le m\le p$ and $|d|\le m$ let $\mathcal G_m=\Z+(m-1)/2$ and $\Phi_m(d)=(m^2-d^2)/4$.
The integers $c+i-(m+1)/2$, $1\le i\le m$, are consecutive with center $c\in\mathcal G_m$.
For $0\le j\le m$, the sums of $j$ distinct elements fill the integer interval from $jc-j(m-j)/2$ to $jc+j(m-j)/2$.
Indeed, moving the first $j$ indices to the last $j$ in reverse order, one unit at a time, increases the sum by one at each step.

For integers $0\le j,k\le m$ let $d=j-k$.
Since the endpoints are integers, the two intervals of sums intersect modulo $p$ if and only if
\[
 \dist{dc}\le\frac{j(m-j)+k(m-k)}2=\Phi_m(d)-\frac{(j+k-m)^2}4.
\]
For each $d$, the right side is largest for $j=J_d$ and $k=I_d$, where
\begin{equation}\label{JI}
 J_d=\lfloor(m+d)/2\rfloor,\qquad I_d=\lfloor(m-d)/2\rfloor.
\end{equation}
Indeed, $j+k\equiv d\pmod2$ and $m-J_d-I_d\in\{0,1\}$.
For $j=J_d$ and $k=I_d$, both values $dc\pm\bigl(\Phi_m(d)-(m-J_d-I_d)/4\bigr)$ are differences of integer endpoints.
Hence $\dist{dc}-\Phi_m(d)+(m-J_d-I_d)/4$ is an integer.
Since $0\le(m-J_d-I_d)/4<1$ and interchanging $j,k$ negates $d$, admissibility is equivalent to
\begin{equation}\label{ap}
 \dist{dc}>\Phi_m(d)\qquad(1\le d\le m).
\end{equation}

\begin{example}\label{smallprime}
For $p=47$ let $A=\{1,4,15,23,26,37\}$.
Then $\Sigma_0(A)=\{0\}$, $\Sigma_1(A)=A$ and
\[
 \Sigma_2(A)=\{2,5,13,16,19,24,27,30,38,41\},\qquad
 \Sigma_3(A)=\{3,6,9,14,17,20,28,31,39,42,45\}.
\]
Since $\sum_{x\in A}x=12$, complementation yields $\Sigma_{6-j}(A)=12-\Sigma_j(A)$ for $j=0,1,2$.
The seven sets are pairwise disjoint, and $F_0(7)=64>47$, so $f(47)=6$ by \eqref{baseline}.

For $c\in\mathcal G_6$, negation and shifts by $47$ reduce $2c$ to an odd integer in $[1,47]$.
For $d=1,2$, \eqref{ap} requires $19\le2c\le37$.
For $d=3$ only $19,21,23,25,37$ remain, and for $d=4$ only $19,37$.
Both fail for $d=5$ since $|5\cdot19-94|=1$ and $|5\cdot37-188|=3$.
Thus $P(47)=5$ by \eqref{ap} with $m=5$, $c=7$.
\end{example}

\begin{lemma}\label{lower}
For every prime $p$ there is an admissible set of $N-1$ consecutive residues.
\end{lemma}
\begin{proof}
Let $m=N-1$, so $p\ge(m+1)^3/\sqrt{32}$ and $1\le m<p$.
For $m=1$ the set $\{1\}$ is admissible.
For $2\le m\le10$ let $c=\lfloor(m-1)^2/4\rfloor+1+(m-1)/2$.
Then $c>\Phi_m(1)$ and $c\ge m/2$, so $dc>\Phi_m(d)$ and $dc+\Phi_m(d)$ increases for $1\le d\le m$.
For $m=2,\ldots,10$ the values of $4((m-1)c+\Phi_m(m-1))$ are $9,29,61,121,201,325,477,689,937$, each less than $(m+1)^3/\sqrt2\le4p$.
Thus \eqref{ap} holds for $d<m$.
For $d=m$ we have $p\nmid 2mc$ since $m<p$ and $0<2c<p$.

For $m=11$ we have $307\le p<389$ since $12\le T<13$ and $p$ is prime.
Let $c=32$ for $p\le313$ and $c=31$ for $p\ge317$.
For $1\le d\le9$ we have $\Phi_m(d)<dc$ and $dc+\Phi_m(d)\le298<p$.
Also $\dist{10c}=|10c-p|\ge7>\Phi_m(10)$ and $p\nmid11c$, proving \eqref{ap}.

For $m\ge12$ let $q$ be the smallest odd integer at least $\sqrt2\,m+2$, let $c_0=2p/q$ and let $c\in\mathcal G_m$ satisfy $|c-c_0|\le1/2$.
Let $v=q/\sqrt2-m$, so $\sqrt2\le v<2\sqrt2$.
Since $T\ge m+1$, we have
\[
 c_0\ge\frac{(m+1)^3}{4(m+v)}
 =\frac{m^2+(3-v)m}{4}+\frac{(v^2-3v+3)m+1}{4(m+v)}
 >\frac{m^2+(3-v)m}{4}.
\]
For $1\le d\le m$ let $e=\min_{k\in\Z}|2d-kq|$.
Then $e>0$ since $q$ is odd and $d<q$, and $\dist{dc}\ge\dist{dc_0}-d/2=ec_0/2-d/2$.
If $e\ge3$, then $\dist{dc}>3m^2/8-m/2>m^2/4$.
If $e=2$, then $d=1$ since $q$ is odd and $q-1>m$, so $\dist{c}\ge c_0-1/2>m^2/4$ by $(3-2\sqrt2)m/4>1/2$.

For $e=1$ we have $d=(q\pm1)/2$.
Since $2\Phi_m(d)+d$ decreases for $d\ge(q-1)/2>1$, substitution of $(q-1)/2$ yields
\[
 2\Phi_m(d)+d\le \frac{m^2}4+\frac{3\sqrt2-2v}4m+\frac12-\frac{(\sqrt2v-3)^2}8<c_0,
\]
where $(3-v)-(3\sqrt2-2v)=3-3\sqrt2+v\ge3-2\sqrt2>2/m$.
Hence $\dist{dc}\ge(c_0-d)/2>\Phi_m(d)$.
\end{proof}

For an integer $l\ge2$, consecutive reduced fractions $B/b<A/a$ among those with positive denominators at most $l$ are \emph{Farey neighbors of order $l$}.
They satisfy
\begin{equation}\label{neighbors}
 bA-aB=1,\qquad a+b>l.
\end{equation}
Starting with consecutive integers, we insert the mediant $(A+B)/(a+b)$ between adjacent fractions whenever $a+b\le l$.
Both new pairs retain determinant one, so each mediant is reduced.
Every intermediate fraction $B/b<h/k<A/a$ with $k>0$ satisfies $k=b(kA-ah)+a(bh-kB)\ge a+b$.
Thus the process includes every reduced fraction of denominator at most $l$ and stops precisely when adjacent denominators sum to more than $l$.

For $2\le m\le p$ consider integers $a,b,q,r$ with
\begin{equation}\label{ab}
 1\le a<b\le m,\qquad \gcd(a,b)=1,\qquad q=a+b>m,\qquad r=b-a.
\end{equation}
Let $K\in\Z$ satisfy $bK\equiv1\pmod q$ and let $B=(bK-1)/q$ and $A=K-B$, so $bA-aB=1$.
For $c\in\R$ we compare $dc-kp$ with $\Phi_m(d)$ at
\begin{equation}\label{pairs}
 (d,k)=(b,B),\quad(-a,-A),\quad(r,B-A).
\end{equation}
Let $u=bc-Bp-\Phi_m(b)$, $v=-ac+Ap-\Phi_m(-a)$ and $w=rc-(B-A)p-\Phi_m(r)$.
Let
\begin{equation}\label{def}
 c_*=\frac{pK}{q}-\frac r4,\quad z=c-c_*,\quad
 V=\frac{2p}q-\frac{m^2}4,\quad Q=V+\frac{q^2-2m^2-r^2}{8}.
\end{equation}
Since $bK-qB=qA-aK=1$, substitution yields
\begin{equation}\label{eq}
 u=Q/2+bz,\qquad v=Q/2-az,\qquad w=V+rz.
\end{equation}
Replacing $K$ by $K+q$ adds $p$ to $c_*$ and preserves the range of $z$ for $c\in\mathcal G_m$.

\begin{lemma}\label{farey}
Let $2\le m\le p$.
An admissible progression of length $m$ exists if and only if there are $a,b,q,r$ as in \eqref{ab}, an inverse $K$ of $b$ modulo $q$ and $c\in\mathcal G_m$ with $u,v,w>0$ in \eqref{eq}.
\end{lemma}
\begin{proof}
Dividing an admissible progression by its common difference yields consecutive residues represented by integers with center $c\in\mathcal G_m$.
By \eqref{ap}, $c/p$ lies strictly between Farey neighbors $B/b<A/a$ of order $m$.
By \eqref{neighbors}, $a\ne b$.
Negating $c$ replaces the neighbors by $-A/a<-B/b$ and preserves \eqref{ap}, so we may assume $b>a$.
Thus \eqref{ab} holds and $K=A+B$ satisfies $bK=qB+1$.
Since $bc-Bp$, $Ap-ac$ and their sum $rc-(B-A)p$ are positive, \eqref{ap} yields $u,v,w>0$.

Conversely, let $u,v,w>0$ and let $B=(bK-1)/q$ and $A=K-B$ as in \eqref{pairs}.
For integers $d,k$ with $0<|d|\le m$, the identity $bA-aB=1$ yields $(d,k)=i(b,B)+j(-a,-A)$ with $i,j\in\Z$.
Since $ij<0$ would imply $|d|\ge a+b>m$, we may negate $(d,k)$ if necessary to ensure $i,j\ge0$.
Then $dc-kp=i(bc-Bp)+j(Ap-ac)$ with both factors in parentheses positive.
If $i>j$, then $d=(i-j)b+jr\ge b$ and $dc-kp\ge bc-Bp>\Phi_m(b)\ge\Phi_m(d)$.
If $i=j$, then $i\ge1$, $d=ir\ge r$ and $dc-kp\ge rc-(B-A)p>\Phi_m(r)\ge\Phi_m(d)$.
If $j>i=0$, then $|d|=ja\ge a$ and $dc-kp\ge Ap-ac>\Phi_m(a)\ge\Phi_m(d)$.
If $j>i\ge1$, then $dc-kp\ge rc-(B-A)p+Ap-ac>\Phi_m(r)+\Phi_m(a)\ge m^2/4$ since $a^2+r^2\le b^2\le m^2$.
Thus \eqref{ap} holds in all four cases.
\end{proof}

For $2\le m\le p$ an integer $m<q<2m$ \emph{passes the test at length $m$} if some $a,b,r,K,c$ satisfy the conditions of Lemma~\ref{farey} for this $q$.
The solutions of \eqref{ab} are exactly $b=(q+r)/2$, $a=q-b$ with $1\le r\le2m-q$, $r\equiv q\pmod2$ and $\gcd(b,q)=1$.
For each such $r$, let $K$ be an inverse of $b$ modulo $q$ and let $c_*,z,V,Q$ be as in \eqref{def}.
By \eqref{eq}, $2\min\{u,v\}=Q+rz-q|z|$, so $q$ passes if and only if for some such $r$ and some $c\in\mathcal G_m$,
\begin{equation}\label{test}
 V+rz>0,\qquad Q+rz>q|z|,\qquad z=c-c_*.
\end{equation}
Since $0<r<q$, the function $z\mapsto\min\{V+rz,Q+rz-q|z|\}$ increases up to $z=\max\{0,(Q-V)/q\}$ and decreases thereafter.
Thus only the smallest $c\in\mathcal G_m$ with $c\ge c_*+\max\{0,(Q-V)/q\}$ and its predecessor $c-1$ need be tested.
Multiplication by $8q$ clears the denominators in \eqref{test}.

The combinations $Q$ and $W=w+(r/a)v$ are independent of $c$ by \eqref{def} and \eqref{eq}, since
\begin{equation}\label{qw}
 \begin{aligned}
 Q&=(2au+2bv)/q,&8qQ&=16p-q(4m^2-q^2+r^2),\\
 W&=V+rQ/(2a),&8(q-r)W&=16p-2qm^2+r(q^2-2m^2-r^2).
 \end{aligned}
\end{equation}
The identities \eqref{def}, \eqref{eq} and \eqref{qw} also hold when $a+b\le m$ provided $bA-aB=1$ and $K=A+B$.
If $m<q<2m$ and $Q,W\ge0$, then
\begin{equation}\label{curves}
 16p\ge
 \begin{cases}
 q(4m^2-q^2),&q\le\sqrt2\,m,\\
 2qm^2-\dfrac{2}{3\sqrt3}(q^2-2m^2)^{3/2},&q\ge\sqrt2\,m.
 \end{cases}
\end{equation}
For $q\le\sqrt2\,m$ the bound follows from $Q\ge0$.
For $q\ge\sqrt2\,m$ it follows from $W\ge0$ and the maximum $\frac{2}{3\sqrt3}(q^2-2m^2)^{3/2}$ of $r(q^2-2m^2-r^2)$ for $r\ge0$, attained at $r=\sqrt{(q^2-2m^2)/3}$.
Both bounds hold for real $p$ in \eqref{qw}.

Both branches in \eqref{curves} are concave, as the first has second derivative $-6q$ and $(q^2-2m^2)^{3/2}$ is convex for $q\ge\sqrt2\,m$.
The values $3m^3$ at $m$ and $(4-4\sqrt2/(3\sqrt3))m^3$ at $2m$ exceed $2\sqrt2\,m^3$ at $\sqrt2\,m$.
Thus $16p\ge2\sqrt2\,m^3$.
For an admissible progression of length $m\ge2$, Lemma~\ref{farey} and \eqref{qw} yield $Q,W>0$, hence $m\le T$.
Together with Lemma~\ref{lower} this proves $N-1\le P(p)\le N$.

For $m\ge62500$, $m<q<2m$, $Q,W\ge0$ and $T<m+0.433$, we claim that
\begin{equation}\label{window}
 |q-\sqrt2\,m|<1.92.
\end{equation}
Indeed, $16p=2\sqrt2\,T^3<2\sqrt2\,m^3+3.68m^2$, less than the values in \eqref{curves} at $m$ and $2m$.
For $q=\sqrt2\,m-1.92$ the excess over $2\sqrt2\,m^3$ divided by $m^2$ is $3.84-3\sqrt2(1.92)^2/m+(1.92)^3/m^2>3.84-16/m$.
For $q=\sqrt2\,m+1.92$ the corresponding quotient is
\[
 3.84-\frac{2}{3\sqrt{3m}}\left(3.84\sqrt2+\frac{(1.92)^2}m\right)^{3/2}>3.84-5/\sqrt m.
\]
Both lower bounds exceed $3.68$, so concavity proves \eqref{window}.

For a positive integer $m$ and an integer $q$ let
\begin{equation}\label{XY}
 \theta=T-m,\qquad \sigma=q-\sqrt2\,m,\qquad
 X=\frac{3\theta}4-\frac{\sigma}{4\sqrt2},\qquad
 Y=\frac{3\theta}4+\frac{\sigma}{4\sqrt2}.
\end{equation}
If $m=N\ge62500$ and $|\sigma|\le3$, then for every real $r$ the expressions for $V,Q$ in \eqref{def} satisfy
\begin{equation}\label{div}
 0\le V-mX\le4,\qquad 0\le Q+r^2/8-mY\le6.
\end{equation}
Indeed, for $q>0$ substitution of $T=m+\theta$ and $q=\sqrt2\,m+\sigma$ in \eqref{def} yields
\begin{equation}\label{expansion}
 V-mX=\frac{\bigl((\sigma/\sqrt2-3\theta/2)^2+3\theta^2/4\bigr)m+\theta^3}{4(m+\sigma/\sqrt2)},\qquad
 Q+r^2/8-mY=V-mX+\sigma^2/8.
\end{equation}
For $m=N$ and $|\sigma|\le3$ we have $0\le\theta<1$ and $(\sigma/\sqrt2-3\theta/2)^2+3\theta^2/4\le(3/\sqrt2+3/2)^2+3/4<14$, whence \eqref{div} follows for $m\ge62500$.

Proposition~\ref{arithmetic}, proved in Section~\ref{sec:centers}, supplies the progressions needed in Section~\ref{sec:sep}.

\begin{proposition}\label{arithmetic}
Let $m=N\ge256000^2$ and let $q$ be an integer.
If $\sigma,X,Y$ in \eqref{XY} satisfy $|\sigma|<1.92$, $X>0.181$ and $Y>0.2915$, then at least one of $q,q+1$ passes the test \eqref{test} at length $m$.
\end{proposition}

\begin{corollary}\label{largeap}
If $N\ge256000^2$ and $T-N\ge0.433$, then $P(p)=N$.
\end{corollary}
\begin{proof}
Let $m=N$.
There exists an integer $q$ with $-0.03325<(q-\sqrt2\,m)/(4\sqrt2)<0.14375$ since the interval for $q$ has length $4\sqrt2\cdot0.177>1$.
Then $|\sigma|<1.92$, and $3\theta/4\ge3\cdot0.433/4=0.32475$ yields $X>0.181$ and $Y>0.2915$ by \eqref{XY}.
By Proposition~\ref{arithmetic} and Lemma~\ref{farey}, $P(p)\ge N$, with equality by \eqref{curves}.
\end{proof}

For $x\in\R$ let $e(x)=\exp(2\pi\mathrm i x)$.
The next estimate follows from Bourgain and Garaev \cite[Theorem~3]{BG} with $k_1=k_2=3$, equal summation ranges and identical indicator weights.

\begin{lemma}\label{bilinear}
Let $n,l,a$ be integers with $1\le n<l$ and $\gcd(a,l)=1$.
For $I\subseteq\{1,\ldots,n\}$ consisting of integers coprime to $l$, let $\bar u$ be an inverse of $u$ modulo $l$ for $u\in I$.
Then, with an absolute implied constant,
\[
 \left|\sum_{u,v\in I}e\left(\frac{a\bar u\bar v}{l}\right)\right|
 \ll n^2(\log l)^4\left(\frac{n^2}{\sqrt l}+\frac{\sqrt l}{n^3}\right)^{1/9}.
\]
\end{lemma}

Let $\mathsf p(j)$ count the unordered partitions of an integer $j\ge0$ into positive parts, with $\mathsf p(0)=1$.
By the asymptotic formula of Hardy and Ramanujan \cite[formula~(1.41)]{HR} we have the following estimate.

\begin{lemma}\label{partition}
For every integer $j\ge0$ we have $\log\mathsf p(j)=\pi\sqrt{2j/3}+O(\log(j+2))$.
\end{lemma}

The next lemma follows from Bergelson, Kolesnik, Madritsch, Son and Tichy \cite[Theorem~2.1]{BK}.

\begin{lemma}\label{primepowers}
For every nonzero real number $\alpha$, the fractional parts $\operatorname{frac}(\alpha p^{1/3})$ are uniformly distributed in $[0,1]$ as $p$ runs through the primes in increasing order.
\end{lemma}

\section{Lifting an admissible set}\label{sec:lift}
An \emph{integer lift} of $S\subseteq\F$ is a set of integers mapping bijectively onto $S$ modulo $p$.
For $\lambda\in\F\setminus\{0\}$ the dilate $\lambda S=\{\lambda x:x\in S\}$ satisfies $F(\lambda S)=F(S)$, and dilation preserves admissibility since it is an automorphism.
For $v,w\in\R$ let $[v,w]_{\Z}=[v,w]\cap\Z$.
For a nonempty finite $E\subseteq\Z$ let $\diam E=\max E-\min E$.
Let $\sset_j(E)$ consist of the integer sums of $j$ distinct elements of $E$ for $0\le j\le |E|$, with $\sset_0(E)=\{0\}$, and let
\begin{equation}\label{extremes}
 L_j(E)=\min\sset_j(E),\qquad U_j(E)=\max\sset_j(E).
\end{equation}

Erd\H os and Straus \cite[proof of Lemma~1.5]{ES} compared translates to estimate the growth of restricted sumsets.
We remove pairs until this comparison places the remaining elements in a short progression, then restore the pairs in reverse order.

\begin{lemma}\label{short-core}
Let $\mathcal A\subseteq\F$ be admissible with $m=|\mathcal A|\ge128$ and $4p<0.71431m^3$.
There exist an integer $b$ with $m/2<b\le m$ and $m-b$ even, and sets $S_n$ for $n=b,b+2,\ldots,m$ with $S_m=\mathcal A$ and $S_n\subseteq S_{n+2}$ for $n<m$.
With $F,F_0$ as in \eqref{baseline},
\begin{equation}\label{chain}
 |S_n|=n,\qquad 0\le F(S_n)-F_0(n)<0.012n^3\qquad(n=b,b+2,\ldots,m).
\end{equation}
Moreover, some nonzero dilate $\lambda S_b$ has a lift $E$ with $\diam E\le b-1+0.085(b^2-2b+3)/(b-3)<1.085b-0.90$.
\end{lemma}
\begin{proof}
We construct the sets in \eqref{chain} starting with $S_m=\mathcal A$.
For $n\ge3$ let $B(n)=F_0(n)-F_0(n-2)=n^2-2n+3$.
If $n>m/2$ and there exist distinct $x,y\in S_n$ with $F(S_n)-F(S_n\setminus\{x,y\})>1.085B(n)$, let $S_{n-2}=S_n\setminus\{x,y\}$ for a pair maximizing the difference.
Otherwise let $b=n$ and stop.
Since each $S_n$ is admissible, summing the differences and using \eqref{baseline} yields $0\le F(S_n)-F_0(n)\le p-F_0(m)-0.085(F_0(m)-F_0(n))$.
Since $p-F_0(m)<(0.71431/4-1/6)m^3<0.012m^3$ and $F_0(m)-F_0(n)\ge(m^3-n^3)/6$, we obtain \eqref{chain} by $0.085/6>0.012$.
If $b\le m/2$, then $0.085(F_0(m)-F_0(b))\ge0.085\cdot7m^3/48>0.012m^3$, a contradiction.
Hence $b\ge65$ and $F(S_b)-F(S_b\setminus\{x,y\})\le1.085B(b)$ for all distinct $x,y\in S_b$.

We estimate the change in $W_j=\Sigma_j(S_b)$, $0\le j\le b$, under translation.
Let $D=S_b-S_b$ and $H(u)=\sum_{j=0}^b|W_j\setminus(W_j+u)|$ for $u\in\F$.
For $u=x-y$ with distinct $x,y\in S_b$, we have $x+\Sigma_{j-1}(S_b\setminus\{x,y\})\subseteq W_j\cap(W_j+u)$ for $1\le j<b$.
Summing yields $H(u)\le F(S_b)-F(S_b\setminus\{x,y\})\le1.085B(b)$, and $H(0)=0$.
For $i\ge1$ let $iD=\{d_1+\cdots+d_i:d_1,\ldots,d_i\in D\}$.
Each summand of $H(u)$ is half the size of the symmetric difference of $W_j$ and $W_j+u$.
Thus $H(u+v)\le H(u)+H(v)$ by the triangle inequality, so $H(u)\le1.085\,iB(b)$ for $u\in iD$.

We show that some nonzero dilate of $S_b$ has a lift of diameter less than $1.6b$.
Assume to the contrary that none does.
Then
\begin{equation}\label{short-growth}
 |D|\ge2.5b,\qquad |2D|\ge5.7b,\qquad |4D|\ge12b.
\end{equation}
By \eqref{baseline}, $0.0045p\ge0.0045m^3/6>12b$.
If $|D|<2.5b<2.6b-3$, Lemma~\ref{ls} places $S_b$ in a progression of length at most $|D|-b+1$.
Dividing by the common difference yields a lift of diameter at most $|D|-b<1.5b$, a contradiction.
Let $i=1$ if $|2D|<5.7b$, or $i=2$ if $|2D|\ge5.7b$ but $|4D|<12b$.
Since $0\in D$, $D=-D$ and $b\ge65$, we have $|iD|\le|2iD|<0.0045p$ and $|iD-iD|=|2iD|<2.6|iD|-3$.
By Lemma~\ref{ls}, some nonzero dilate $\lambda(iD)$ has a lift of diameter $l\le|2iD|-|iD|<3.2ib<p/2$.

We deduce that $\lambda S_b$ has a lift of diameter at most $l/(2i)$.
Translating the lift of $\lambda(iD)$ by a multiple of $p$, we may assume that $0$ represents $0$.
The representatives of opposite residues sum to a multiple of $p$ of absolute value at most $2l<p$, hence to zero.
Since these representatives differ by at most $l$, all lie in $[-l/2,l/2]$.
For $d\in D$, the residues $0,\lambda d,\ldots,i\lambda d$ belong to $\lambda(iD)$ since $0\in D$.
Successive differences of their representatives are congruent and have absolute value at most $l<p/2$, hence are equal.
Thus $\lambda d$ has a representative in $[-l/(2i),l/(2i)]$.
For $x_0\in S_b$ we can thus represent $\lambda(S_b-x_0)$ in this interval.
Differences of the representatives lie in $\lambda D$ modulo $p$ and have absolute value at most $l/i<p/2$, so by uniqueness they too lie in $[-l/(2i),l/(2i)]$.
Translating back yields a lift of diameter at most $l/(2i)<1.6b$, a contradiction proving \eqref{short-growth}.

We bound the sum of $H(u)$ over $12b$ elements of $4D$.
By Corollary~\ref{cd}, $|3D|\ge\min\{p,|D|+|2D|-1\}\ge8.2b-1$.
Let $0D=\{0\}$ and order $4D$ by first appearance in the nested sets $iD$, $0\le i\le4$.
By \eqref{short-growth} there are at least $12b$ elements, and the set $U$ of the first $12b$ satisfies $|U\cap iD|=\min\{12b,|iD|\}$.
If $i$ is minimal with $u\in iD$, then $H(u)\le1.085\,iB(b)$ and $u\in jD$ for exactly $4-i$ indices $0\le j\le3$.
Thus
\begin{equation}\label{short-upper}
 \sum_{u\in U}H(u)\le1.085B(b)\left(4|U|-\sum_{i=0}^3|U\cap iD|\right)\le31.6b\cdot1.085B(b).
\end{equation}

For a lower bound let $a_j=\min\{6b,j(b-j)+1\}$ for $0\le j\le b$.
By admissibility, Lemma~\ref{dh} for $j\ge1$ and $W_0=\{0\}$, we have $|W_j|\ge j(b-j)+1\ge a_j$.
By disjointness, $p-|W_j|\ge\sum_{i\ne j}|W_i|\ge F_0(b)-(j(b-j)+1)\ge a_j$ since $F_0(b)\ge2(b^2/4+1)$.
Let $t=|W_j|-a_j$.
If $t>0$, Lemma~\ref{pollard} with $W_j,-W_j$ yields $\sum_{u\in\F}\min\{t,r_{W_j,-W_j}(u)\}\ge t(|W_j|+a_j)$ since $|W_j|+a_j\le p$.
For $t=0$ both sides vanish.
Subtracting from $\sum_{u\in\F}r_{W_j,-W_j}(u)=|W_j|^2$ yields $\sum_{u\in\F}\max\{0,r_{W_j,-W_j}(u)-t\}\le a_j^2$.
Since $r_{W_j,-W_j}(u)=|W_j\cap(W_j+u)|$,
\[
 \sum_{u\in U}|W_j\setminus(W_j+u)|=\sum_{u\in U}\bigl(a_j+t-r_{W_j,-W_j}(u)\bigr)\ge12ba_j-a_j^2.
\]
We have $a_j=6b$ for $7\le j\le b-7$ and $0\le6b-a_j\le(6-j)b+j^2$ for $0\le j\le6$.
Since $12ba_j-a_j^2=36b^2-(6b-a_j)^2$ and $a_{b-j}=a_j$,
\[
 \sum_{u\in U}H(u)\ge36b^2(b+1)-2\sum_{j=0}^6\bigl((6-j)b+j^2\bigr)^2\ge(36b-154)b^2,
\]
where $2\sum_{j=0}^6(6-j+j^2/65)^2<190$.
This contradicts \eqref{short-upper} since $(36b-154)b>31.6\cdot1.085B(b)$ for $b\ge65$.

Let $E$ be a lift of a dilate $\lambda S_b$ with $L=\diam E<1.6b$.
For $E'=E-\min E$ we have $0,L\in E'\subseteq[0,L]_{\Z}$.
We show that $\sset_j(E')$ represents all residues modulo $L$ for $2\le j\le b-2$.
By complementation it suffices to consider $j\le b/2$.
Let $h=\lceil\log_2 L\rceil$.
Since $h\le7$ for $65\le b\le80$ and $h\le\log_2(1.6b)+1\le b/10+1/2$ for $b\ge80$, we have $b-2h+1\ge0.8b>L/2$.
For $j\ge h$ there are $h$ disjoint pairs with differences $1,2,4,\ldots,2^{h-1}$ modulo $L$.
Indeed, after removing at most $h-1$ pairs, at least $b-2(h-1)-1>L/2$ distinct residues remain, so their set intersects every translate of itself.
By binary expansion, sums of one element from each pair cover a translate of $[0,2^h-1]_{\Z}$ modulo $L$.
Adding the sum of any $j-h\le b-2h$ elements not in the pairs preserves coverage.
For $2\le j<h$ let $Y$ be the residues after removing any $j-2$ elements.
For every residue $v$ modulo $L$, $|Y\cap(v-Y)|\ge2(b-j+1)-L>2$ since $|Y|\ge b-j+1$.
At most two residues satisfy $2y=v$, so two distinct elements of $Y$ sum to $v$.
Adding back the sum of the $j-2$ elements preserves coverage.

Finally we bound $L$ using $H(\lambda^{-1}L)$.
Modulo $p$, $\sset_j(E')$ reduces to $\lambda W_j-j\min E$.
By \eqref{baseline}, $(b+1)L<1.6b(b+1)<F_0(b)\le p$.
Thus reduction is injective on $[0,(b+1)L]_{\Z}$ and $|W_j\setminus(W_j+\lambda^{-1}L)|=|\sset_j(E')\setminus(\sset_j(E')+L)|$.
In each represented class modulo $L$ the smallest sum is absent from $\sset_j(E')+L$.
There is one class for $j=0,b$ and $b-1$ classes for $j=1,b-1$ by complementation, since only $0,L$ coincide modulo $L$ in $E'$.
For $2\le j\le b-2$ all $L$ classes occur.
Since $\lambda^{-1}L\in S_b-S_b=D$, we obtain
\[
 1.085B(b)\ge H(\lambda^{-1}L)\ge2b+(b-3)L=B(b)+(b-3)(L-b+1).
\]
Thus $L\le b-1+0.085B(b)/(b-3)<1.085b-0.90$ since $B(b)/(b-3)=b+1+6/(b-3)$ and $b\ge65$.
\end{proof}

For a nonempty set $E=\{f_1<\cdots<f_n\}\subseteq\Z$, a hole of $E$ is an integer in $[f_1,f_n]_{\Z}\setminus E$.
For $1\le i<n$ and nonnegative integers $h,t$ let
\begin{equation}\label{gaps}
 \begin{aligned}
 g_i&=f_{i+1}-f_i-1,& w_i&=\min(i,n-i),\\
 \Gamma_E(h)&=\sum_{i=1}^{n-1}\min(w_i,h)g_i,&
 R_t(E)&=\sum_{\substack{1\le i<n\\w_i>t}}g_i.
 \end{aligned}
\end{equation}
Thus $g_i$ counts the holes between $f_i$ and $f_{i+1}$, and $R_t(E)$ counts those of $\{f_{t+1},\ldots,f_{n-t}\}$ for $2t<n$.
For $0\le j\le n$, the last $j$ elements include $\min(j,n-i)$ elements greater than $f_i$, the first $j$ only $\max(0,j-i)$.
Hence the weight of $f_{i+1}-f_i=1+g_i$ in $U_j(E)-L_j(E)$ is $\min(j,n-i)-\max(0,j-i)=\min(w_i,j,n-j)$.
The unit differences alone contribute $j(n-j)$ as for consecutive integers, so
\begin{equation}\label{capped}
 U_j(E)-L_j(E)=j(n-j)+\Gamma_E(\min(j,n-j)).
\end{equation}
For $h\ge t+1$ the weight in $\Gamma_E(h)$ is at least one for every hole and at least $t+1$ for those counted by $R_t(E)$, whence
\begin{equation}\label{holecost}
 (t+1)R_t(E)\le \Gamma_E(h),\qquad \diam E\le n-1+\Gamma_E(h)-tR_t(E).
\end{equation}

\begin{lemma}\label{offsets}
Let $E=\{f_1<\cdots<f_n\}\subseteq\Z$ and let $j,t$ be integers with $0\le t<j<n-t$.
With the notation of \eqref{extremes} and \eqref{gaps}, each of the conditions $L_j(E)+d\notin\sset_j(E)$ and $U_j(E)-d\notin\sset_j(E)$ holds for at most $R_t(E)$ integers $d\in[0,n-2t-1]_{\Z}$.
\end{lemma}
\begin{proof}
Replacing $f_a$ by $f_b$ in the first $j$ elements yields $L_j(E)+f_b-f_a\in\sset_j(E)$ for $t+1\le a\le j<b\le n-t$.
Starting with $(a,b)=(j,j+1)$, we increase $b$ to $n-t$ and then decrease $a$ to $t+1$ in unit steps, obtaining $n-2t-1$ strictly increasing differences.
The largest is $f_{n-t}-f_{t+1}=n-2t-1+R_t(E)$, so at most $R_t(E)$ positive offsets up to $n-2t-1$ are missing, and $L_j(E)\in\sset_j(E)$.
Replacing $E$ by $-E$ proves the other bound since $R_t(-E)=R_t(E)$ and $L_j(-E)=-U_j(E)$.
\end{proof}

\begin{lemma}\label{restoredense}
Let $B\subseteq\Z$ have $b$ elements and $r=\diam B-b+1$ holes.
For integers $2\le s\le b/2$ with $b-s>r$ we have $[L_s(B)+2r,U_s(B)-2r]_{\Z}\subseteq\sset_s(B)$ in the notation of \eqref{extremes}.
\end{lemma}
\begin{proof}
Let $X_i=L_i(B)+U_{s-i}(B)$ for $1\le i<s$.
We first show that $[X_{i+1},X_i]_{\Z}\subseteq\sset_s(B)$ for $1\le i\le s-2$.
We subtract the sum of the $i-1$ smallest and $s-i-2$ largest elements of $B$ from both endpoints.
Each difference is the sum of the two extremes of the remaining set and a third element, the second smallest for $X_{i+1}$ and the second largest for $X_i$.
After translation to minimum zero, the remaining $b-s+3$ elements have $r'\le r$ holes and maximum $l=b-s+2+r'$.
It suffices to represent $l+z$ by three distinct elements for every integer $0<z<l$.
If no representation exists, $z$ is a hole since $0,z,l$ would suffice.
Each pair of distinct integers in $(0,z)$ of sum $z$ contains a hole, since we could otherwise add $l$.
Likewise each pair in $(z,l)$ of sum $l+z$ contains a hole, since we could add $0$.
These pairs are disjoint, so
\[
 r'\ge1+\lfloor(z-1)/2\rfloor+\lfloor(l-z-1)/2\rfloor\ge(l-2)/2=(b-s+r')/2,
\]
contrary to $b-s>r\ge r'$.

We next cover $[L_s(B)+2r,X_{s-1}]_{\Z}$.
After removing the $s-2$ smallest elements of $B$, let $u,v$ be the endpoints of the remaining set and $r'$ its number of holes.
Each $z\in[2u+2r'+1,2v-2r'-1]_{\Z}$ admits at least $2r'+2$ integers $x$ with $x,z-x\in[u,v]_{\Z}$.
At most $2r'$ choices involve a hole and at most one has $2x=z$.
The interval of pair sums contains $u+v$ since $v-u=b-s+1+r'>2r'+1$ and starts at most $2r$ above the minimum pair sum.
Adding back the sum of the $s-2$ smallest elements proves the inclusion up to $X_{s-1}$.
The argument for $-B$ yields $[X_1,U_s(B)-2r]_{\Z}\subseteq\sset_s(B)$.
For $s=2$ we have $X_{s-1}=X_1$, and otherwise the intervals $[X_{i+1},X_i]_{\Z}$ cover $[X_{s-1},X_1]_{\Z}$.
\end{proof}

Let $E=\{f_1<\cdots<f_n\}\subseteq\Z$ and let $t,j$ be integers with $0\le t<j\le n/2$.
With $R_t(E)$ as in \eqref{gaps}, we have
\begin{equation}\label{restorecrit}
 \begin{aligned}
 &j-t\ge2,\quad n-j-t>R_t(E),\quad (j-t)(n-j-t)\ge\diam E+3R_t(E)-1\\
 &\qquad\Longrightarrow [L_j(E)+2R_t(E),U_j(E)-2R_t(E)]_{\Z}\subseteq\sset_j(E).
 \end{aligned}
\end{equation}
Indeed, $B=\{f_{t+1},\ldots,f_{n-t}\}$ has $n-2t$ elements and $R_t(E)$ holes.
Since $2\le j-t\le(n-2t)/2$ and $n-j-t>R_t(E)$, Lemma~\ref{restoredense} yields an interval in $\sset_{j-t}(B)$ of diameter at least $(j-t)(n-j-t)-3R_t(E)$ by \eqref{capped} and $\Gamma_B(j-t)\ge R_t(E)$.
We translate this interval by the sum of the first $t$ elements of $E$, replacing them one at a time by the last $t$ elements.
Each shift is at most $\diam E\le(j-t)(n-j-t)-3R_t(E)+1$, so the intervals overlap or are adjacent, covering from $L_j(E)+2R_t(E)$ to $U_j(E)-2R_t(E)$.
Complementation yields the inclusion for order $n-j$.

\begin{lemma}\label{restore}
Let $S\subseteq S'\subseteq\F$ with $S'$ admissible, $|S|=n$ and $|S'|=l=n+2$.
Let $E=\{f_1<\cdots<f_n\}$ be a lift of $S$ and let $d,\eta,h,J$ be integers with $d,\eta\ge0$, $1\le h\le J$ and $2J+2\le n$.
With $L_i(E),U_i(E)$ as in \eqref{extremes}, suppose that for every integer $J\le i\le n-J$ we have
\[
 I_i=[L_i(E)+d,U_i(E)-d]_{\Z}\subseteq\sset_i(E),\qquad i(n-i)+1-\eta\le |I_i|<p/2.
\]
With $F,F_0$ as in \eqref{baseline}, let $u=\lfloor(F(S')-F_0(l))/(n-2J-1)\rfloor$.
Let $E'$ be the lift of $S'$ obtained by adjoining to $E$, for each residue in $S'\setminus S$, an integer representative of minimum distance to $[f_1,f_n]$.
If
\[
 u+l+\eta+\diam E\le J(n-J)+1-\eta,\qquad 2d<F_0(l)-\lfloor l^2/4\rfloor-1,\qquad d\le n-2h,
\]
then $\Gamma_{E'}(h)\le u$, with $\Gamma_{E'}$ as in \eqref{gaps}.
\end{lemma}
\begin{proof}
We first bound the distance of each $x\in E'\setminus E$ from $[f_1,f_n]$ by $u+l+\eta$.
Assume to the contrary that all representatives of one residue in $S'\setminus S$ have greater distance.
For $J+2\le j\le n-J$, both $I_j$ and $x+I_{j-1}$ reduce into $\Sigma_j(S')$ for every representative $x$ of this residue.
If the intervals are disjoint modulo $p$, the translate contributes $|I_{j-1}|\ge J(n-J)+1-\eta\ge u+l+\eta+\diam E>u+l+\eta$ further residues.
Otherwise some representative $x$ makes the intervals intersect in $\Z$.
The left and right endpoints shift by $x-f_j$ and $x-f_{n-j+1}$, both of the same sign and of absolute value at least $u+l+\eta+1$.
Thus the union contains at least $|I_j|+u+l+\eta+1$ integers and reduces injectively since it is an interval of size at most $|I_j|+|I_{j-1}|<p$.
In either case
\[
 |\Sigma_j(S')|-j(l-j)-1\ge |I_j|+u+l+\eta-j(l-j)\ge u+l+1-2j.
\]
The indices $J+2\le j\le n-J$ have mean $l/2$.
For every $j$, $|\Sigma_j(S')|\ge j(l-j)+1$ by admissibility, Lemma~\ref{dh} for $j\ge1$ and $\Sigma_0(S')=\{0\}$.
Thus $F(S')-F_0(l)\ge(n-2J-1)(u+1)$, contrary to the definition of $u$.

For $J+2\le j\le n-J$ we combine four intervals in $\sset_j(E')$.
For $Y\subseteq E'\setminus E$ let $i=j-|Y|$ and $I(Y)=\sum_{y\in Y}y+I_i$.
Adjoining $x\in(E'\setminus E)\setminus Y$ to $Y$ shifts the endpoints by $x-f_i$ and $x-f_{n-i+1}$.
Both shifts have absolute value at most $u+l+\eta+\diam E\le J(n-J)+1-\eta\le|I(Y)|$.
Thus $I(Y)$ and $I(Y\cup\{x\})$ overlap or are adjacent.
The four intervals form one interval since every $Y$ is obtained from $\varnothing$ by adjoining elements.
Every $j$-element subset of $E'$ consists of such a $Y$ and $j-|Y|$ elements of $E$, so
\[
 [L_j(E')+d,U_j(E')-d]_{\Z}=\bigcup_{Y\subseteq E'\setminus E}I(Y)\subseteq\sset_j(E').
\]
If $U_j(E')-L_j(E')+1>p$, the union represents at least $p-2d$ residues.
By $|\Sigma_i(S')|\ge i(l-i)+1$, the other orders require at least $F_0(l)-j(l-j)-1>2d$ further residues, contrary to admissibility.
Thus reduction is injective on $[L_j(E'),U_j(E')]_{\Z}$.

Finally, any missing sum in $[L_j(E'),U_j(E')]_{\Z}$ is within $d-1$ of an endpoint.
Since $\min(j,l-j)\ge h+2$ and $d\le l-2(h+1)$, Lemma~\ref{offsets} for $E'$ with $t=h+1$ bounds the number at each end by $R_{h+1}(E')$.
Each hole counted by $R_{h+1}(E')$ contributes at least two to $\Gamma_{E'}(\min(j,l-j))-\Gamma_{E'}(h)$ by \eqref{gaps}.
Hence \eqref{capped} yields
\[
 |\Sigma_j(S')|=|\sset_j(E')|\ge U_j(E')-L_j(E')+1-2R_{h+1}(E')\ge j(l-j)+1+\Gamma_{E'}(h).
\]
Summing over $J+2\le j\le n-J$ yields $(n-2J-1)\Gamma_{E'}(h)\le F(S')-F_0(l)$, whence $\Gamma_{E'}(h)\le u$.
\end{proof}

\begin{proposition}\label{lift}
Let $\mathcal A\subseteq\F$ be admissible with $m=|\mathcal A|\ge128$ and $4p<0.71431m^3$.
Let $t=\lfloor0.05m\rfloor$.
There exist $\lambda\in\F\setminus\{0\}$ and a lift $E$ of $\lambda\mathcal A$ with $\Gamma_E(t+1)\le0.016m^2$ in the notation of \eqref{gaps}.
Moreover, for every integer $\lceil0.09m\rceil\le j\le m-\lceil0.09m\rceil$ the endpoints in \eqref{extremes} satisfy
\begin{equation}\label{large-orders}
 [L_j(E)+2R_t(E),U_j(E)-2R_t(E)]_{\Z}\subseteq\sset_j(E).
\end{equation}
\end{proposition}
\begin{proof}
For $b,S_n,\lambda$ as in Lemma~\ref{short-core}, we construct lifts $E_n$ of $\lambda S_n$ with $\Gamma_{E_n}(t_n+1)\le0.016n^2$, where $t_n=\lfloor0.05n\rfloor$ and $n=b,b+2,\ldots,m$.
Let $E_b$ be the lift in Lemma~\ref{short-core}.
It has fewer than $0.085b+0.1$ holes, so $\Gamma_{E_b}(t_b+1)\le(0.05b+1)(0.085b+0.1)<0.016b^2$.

We verify the interval conditions of Lemma~\ref{restore} for $E_n$.
Let $J=\lceil0.09n\rceil$ and $d=2R_{t_n}(E_n)$.
For $J\le j\le n/2$, \eqref{holecost} yields $R_{t_n}(E_n)\le0.016n^2/(t_n+1)\le0.32n<n-j-t_n$, and $j-t_n\ge0.04n>2$.
Since $(j-t_n)(n-j-t_n)$ is increasing for $0.09n\le j\le n/2$ and $t_n\ge3$, we obtain
\[
 (j-t_n)(n-j-t_n)\ge0.04\cdot0.86n^2>n+0.016n^2\ge\diam E_n+3R_{t_n}(E_n).
\]
Thus \eqref{restorecrit} and complementation yield $I_j=[L_j(E_n)+d,U_j(E_n)-d]_{\Z}\subseteq\sset_j(E_n)$ for $J\le j\le n-J$, proving \eqref{large-orders} when $n=m$.
Since $\Gamma_{E_n}(J)\ge(t_n+1)R_{t_n}(E_n)\ge2d$, \eqref{capped} yields $|I_j|\ge j(n-j)+1$.
By \eqref{gaps}, $\Gamma_{E_n}(\lfloor n/2\rfloor)\le n\Gamma_{E_n}(t_n+1)/(2(t_n+1))\le0.16n^2$, so $|I_j|\le0.41n^2+1<p/2$ by \eqref{baseline}.

For $n<m$ let $l=n+2$, $S=\lambda S_n$, $S'=\lambda S_l$, $\eta=0$ and $h=t_l+1$ in Lemma~\ref{restore}.
Since $l\ge67$, we have $n-2J-1\ge0.82l-4.64>0.75l$.
By \eqref{chain}, $F(S')=F(S_l)$ implies $u<0.012l^3/(0.75l)=0.016l^2$ for $u$ in Lemma~\ref{restore}.
Thus \eqref{holecost} yields $u+l+\diam E_n\le0.016(l^2+n^2)+2n+1<0.0819n^2\le J(n-J)$.
Finally $1\le h\le J$, $d\le0.64n\le n-2h$ and $2d\le1.28n<F_0(l)-l^2/4-1$.
Hence Lemma~\ref{restore} yields a lift $E_l$ of $\lambda S_l$ with $\Gamma_{E_l}(t_l+1)\le u<0.016l^2$.
Induction now yields the required lift $E=E_m$.
\end{proof}

\section{Sums of different numbers of elements}\label{sec:sep}
Let $E=\{f_1<\cdots<f_m\}$ be a lift of an admissible set in $\F$, where $1\le m\le p$.
For $d\in\Z$ with $0<|d|\le m$ let $J_d,I_d$ be as in \eqref{JI}.
We express $L_{J_d}(E)-U_{I_d}(E)$ in \eqref{extremes} via the gaps in \eqref{gaps}.
Let $j_0=\lfloor m/2\rfloor+1$ and $c=f_{j_0}-j_0+(m+1)/2\in\mathcal G_m$.
The $m$ consecutive integers centered at $c$ have $f_{j_0}$ at position $j_0$ and yield the difference $dc-\Phi_m(d)+(m-J_d-I_d)/4$ by \eqref{JI}.
In the difference, the first $J_d$ positions have sign $+1$, the last $I_d$ sign $-1$ and any remaining position sign zero.
Since $J_d+I_d\in\{m-1,m\}$, the first $i$ signs sum to $\min(i,J_d)-\max(0,i-m+I_d)=\min(i,m+d-i)$ and the rest to $d-\min(i,m+d-i)$.
Each gap $g_i$ shifts the first $i$ elements left by $g_i$ if $i<j_0$ and the last $m-i$ right by $g_i$ otherwise.
Thus
\begin{equation}\label{loss}
 \begin{aligned}
 l_d(i)&=
 \begin{cases}
 \min(i,m+d-i),&1\le i\le\lfloor m/2\rfloor,\\
 \min(m-i,i-d),&\lfloor m/2\rfloor<i<m,
 \end{cases}\\
  L_{J_d}(E)-U_{I_d}(E)&=dc-\Phi_m(d)+\frac{m-J_d-I_d}4-\sum_{i=1}^{m-1}g_i l_d(i).
 \end{aligned}
\end{equation}

We next separate intervals of sums of different orders.
Suppose that $\nu,D$ are integers with $\nu\ge1$, $m-2\nu\ge2$, $D\ge0$ and
\begin{equation}\label{trimmed-small}
 [L_j(E)+D,U_j(E)-D]_{\Z}\subseteq\sset_j(E)\quad(\nu\le j\le m-\nu),
 \qquad 3D<\nu(m-\nu).
\end{equation}
Let $\mu_E=m^{-1}\sum_{i=1}^m f_i$.
For $\nu\le j\le m-\nu$ we have
\[
 j\mu_E-L_j(E)=\frac1m\sum_{i=1}^j\sum_{k=j+1}^m(f_k-f_i)
 \ge\frac1m\sum_{i=1}^j\sum_{k=j+1}^m(k-i)=\frac{j(m-j)}2>D.
\]
Replacing $E$ by $-E$ yields $U_j(E)-j\mu_E>D$.
Thus $[L_j(E)+D,U_j(E)-D]$ contains $j\mu_E$.
The intervals are disjoint modulo $p$ since any overlap would contain an integer, contrary to \eqref{trimmed-small} and admissibility.
For $0<|d|\le m-2\nu$ we have $\nu\le J_d,I_d\le m-\nu$, so $d\mu_E=(J_d-I_d)\mu_E\notin p\Z$.

Let $B/b,A/a$ be the Farey neighbors of order $m-2\nu$ with $B/b<\mu_E/p<A/a$.
If $b<a$, we replace $E$ by $-E$ and $(B,b,A,a)$ by $(-A,a,-B,b)$.
Reflection reverses the gaps, preserves $\Gamma_E(h),R_t(E)$ and negates $\sset_j(E)$, so \eqref{trimmed-small} still holds.
We recompute $c,\mu_E,L_j(E),U_j(E)$ after ordering $-E$ increasingly.
By \eqref{neighbors}, $1\le a<b\le m-2\nu$, $bA-aB=1$ and $q=a+b\ge m-2\nu+1$.
For $r=b-a$ and $K=A+B$ we have $bK-qB=1$, so \eqref{def}, \eqref{eq} and \eqref{qw} hold even if $q\le m$.

For each $(d,k)$ in \eqref{pairs} let
\begin{equation}\label{bettertrim}
 \delta_d=U_{I_d}(E)+kp-L_{J_d}(E).
\end{equation}
We claim that $\delta_d\le D-1$.
Indeed $b\mu_E>Bp$ and $-a\mu_E>-Ap$ imply $r\mu_E>(B-A)p$, so $J_d\mu_E>I_d\mu_E+kp$ in all three cases.
By disjointness the interval for $J_d$ lies to the right of that for $I_d$ translated by $kp$, whence $L_{J_d}(E)+D>U_{I_d}(E)-D+kp$ and $\delta_d<2D$.
If $\delta_d\ge D$, then $U_{J_d}(E)-L_{J_d}(E)\ge J_d(m-J_d)>3D$ by \eqref{capped} and \eqref{trimmed-small}.
Hence $L_{J_d}(E)+\delta_d=U_{I_d}(E)+kp\in\sset_{J_d}(E)$ by \eqref{trimmed-small}, contrary to admissibility.

We estimate the contributions of the gaps to $Q$ and $W$.
By \eqref{loss} and \eqref{bettertrim},
\begin{equation}\label{gapvalue}
 dc-kp-\Phi_m(d)=\sum_{i=1}^{m-1}g_i l_d(i)-\delta_d-\frac{m-J_d-I_d}4.
\end{equation}
For $d=b,-a,r$ the left side of \eqref{gapvalue} is $u,v,w$ in that order.
By \eqref{qw}, $Q=2(au+bv)/q$ and $W=(aw+rv)/a$.
For $\tau=m-b$ the weights of $g_i$ in $au+bv$ and $aw+rv$ satisfy
\begin{equation}\label{gapweights}
 \begin{aligned}
  a l_b(i)+b l_{-a}(i)&\ge q\min(w_i,\tau/2),\\
  a l_r(i)+r l_{-a}(i)&\ge b\min(w_i,\tau/2).
 \end{aligned}
\end{equation}
On each side of $m/2$, \eqref{loss} expresses $l_d(i)$ as a minimum of two affine functions of $w_i$, hence a concave function on $[0,m/2]$.
For $w_i\le\tau/2$ we have $l_b(i)=l_{-a}(i)=l_r(i)=w_i$.
For $w_i=m/2$ the left sides of \eqref{gapweights} are $qm/2-ab\ge q\tau/2$ and $bm/2-ar\ge b\tau/2$, since $2a\le q$ and $2ar\le(a+r)^2=b^2$.
Concavity on $[\tau/2,m/2]$ proves \eqref{gapweights}.
Neither \eqref{gapvalue} nor \eqref{gapweights} requires \eqref{trimmed-small} when $1\le a<b\le m$, $r=b-a$, $q=a+b$.

Under \eqref{trimmed-small}, $\delta_d\le D-1$ in \eqref{bettertrim}.
Since $m-J_d-I_d\le1$, \eqref{gaps}, \eqref{gapvalue} and \eqref{gapweights} yield
\begin{equation}\label{capdet}
 \min\{Q/2,aW/b\}\ge\Gamma_E(\lfloor\tau/2\rfloor)+3/4-D.
\end{equation}

\begin{lemma}\label{smallgap}
Let $E=\{f_1<\cdots<f_m\}$ be a lift of an admissible set in $\F$ with $P(p)<m$.
Let $a,b,q,r$ satisfy \eqref{ab} with $r<a$, and let $A,B$ be integers with $bA-aB=1$.
Let $\tau=m-b$ and $s=\lfloor\tau/2\rfloor\ge6$.
For each $(d,k)$ in \eqref{pairs} suppose that $\delta_d\le m-2s+1$, with the notation of \eqref{JI}, \eqref{extremes} and \eqref{bettertrim}.
Then $Q,W$ defined by \eqref{def} and \eqref{qw} satisfy
\begin{equation}\label{obstruction}
 Q\ge\tau+3/2,\qquad W\ge\tau-9/2.
\end{equation}
\end{lemma}
\begin{proof}
Let $g_i,w_i$ be as in \eqref{gaps}, $j_0=\lfloor m/2\rfloor+1$ and $c=f_{j_0}-j_0+(m+1)/2$.
Since $K=A+B$ satisfies $bK-qB=1$, \eqref{def} and \eqref{eq} determine $u,v,w$.
By \eqref{qw}, \eqref{gapvalue} and \eqref{gapweights}, $g_i$ has weight at least $2\min(w_i,\tau/2)$ in $Q$ and $(b/a)\min(w_i,\tau/2)$ in $W$.

We show that both weights are at least $\tau$ if $\min\{l_b(i),l_{-a}(i)\}<0$ in \eqref{loss}.
Then $w_i>\tau$, proving the bound for $Q$.
For $W$ the weight $l_r(i)+(r/a)l_{-a}(i)$ is concave in $w_i$ on each side of $m/2$.
Since $a>\tau$ by \eqref{ab}, $l_r(i)=\tau$ and $l_{-a}(i)\ge0$ for $w_i=\tau$.
For $w_i=m/2$ the weight exceeds $\tau$ since $bm/(2a)-r-\tau=(q-m)/2+(m-a)r/(2a)>0$, proving the bound throughout $[\tau,m/2]$.

Let $\Delta_*=\max\{\delta_b,\delta_{-a},\delta_r\}$ and suppose first that $\Delta_*\le1$.
Admissibility excludes $\delta_d=0$.
If $\delta_d=1$ and $g_{J_d}=0$, replacing $f_{J_d}$ by $f_{J_d+1}$ in $L_{J_d}(E)$ yields $L_{J_d}(E)+1=U_{I_d}(E)+kp$, a contradiction.
Thus $\delta_d\le2g_{J_d}-1$, so \eqref{gapvalue} and $m-J_d-I_d\le1$ yield
\[
 dc-kp-\Phi_m(d)\ge3/4+\sum_{i=1}^{m-1}g_i l_d(i)-2g_{J_d}.
\]
By \eqref{JI} and \eqref{loss}, $w_{J_d},l_d(J_d)\ge s\ge6$, so subtracting $2$ from $l_d(J_d)$ preserves its sign.
For these indices \eqref{gapweights} yields weights of at least $2s$ in $Q$ and $(b/a)s$ in $W$ before subtraction.
By \eqref{qw} the decreases are at most $4(a+b)/q=4$ in $Q$ and $2(a+r)/a=2b/a$ in $W$, so both weights remain nonnegative.

Some $g_i>0$ must have $\min\{l_b(i),l_{-a}(i)\}<0$.
Indeed $r<a$ and $a+r=b\le m$ imply $r<m/2$, so $l_r(i)\ge0$ for every $i$ and $w>0$.
By Lemma~\ref{farey}, $P(p)<m$ forces $u\le0$ or $v\le0$, which requires such a gap.
Since $J_b\ge b>m/2$ and $J_{-a}\le(m-a)/2$, both $l_b,l_{-a}$ are nonnegative at $J_b,J_{-a}$ by \eqref{loss}, so $i\notin\{J_b,J_{-a}\}$.
Thus $g_i$ has weight at least $\tau$ in $Q$ and $\tau-2$ in $W$, allowing for $i=J_r$.
Hence $Q\ge\tau+3/2$ and $W\ge\tau-2+3b/(4a)$, proving \eqref{obstruction}.

Suppose now that $\delta_d=\Delta_*\ge2$ for some $(d,k)$ in \eqref{pairs}.
For each integer $0\le j\le\Delta_*$ we have $L_{J_d}(E)+j=U_{I_d}(E)-(\Delta_*-j)+kp$.
Since $J_d-I_d=d\ne0$, admissibility forces $L_{J_d}(E)+j\notin\sset_{J_d}(E)$ or $U_{I_d}(E)-(\Delta_*-j)\notin\sset_{I_d}(E)$.
By \eqref{JI}, $s\le J_d,I_d\le m-s$, and both offsets run through $[0,\Delta_*]_{\Z}$ with $\Delta_*\le m-2s+1$.
By Lemma~\ref{offsets} with $t=s-1$, each exclusion holds for at most $R_{s-1}(E)$ values of $j$.
Thus $3\le\Delta_*+1\le2R_{s-1}(E)$ and $R_{s-1}(E)\ge2$.
By \eqref{holecost}, $\Gamma_E(s)-\Delta_*\ge(s-2)R_{s-1}(E)+1\ge2s-3$.
Since $s\le\tau/2$ and $m-J_d-I_d\le1$, \eqref{gapvalue} and \eqref{gapweights} imply
\[
 \min\{Q/2,aW/b\}\ge\Gamma_E(s)-\Delta_*-1/4\ge 2s-13/4.
\]
Now $s\ge6$ and $\tau\le2s+1$ imply $4s-13/2\ge\tau+3/2$ and $2s-13/4\ge\tau-9/2$, as required.
\end{proof}

\begin{lemma}\label{gapbudget}
Let $\mathcal A\subseteq\F$ be admissible with $m=|\mathcal A|\ge128$ and $4p<0.71431m^3$.
Let $\nu=\lceil0.05m\rceil$ and $t=\lfloor0.024m\rfloor$.
There is a lift $E$ of a nonzero dilate of $\mathcal A$ satisfying \eqref{trimmed-small} with $D=2R_t(E)$, where $R_t(E)$ and $\Gamma_E$ are defined in \eqref{gaps}.
The Farey neighbors $B/b<\mu_E/p<A/a$ of order $m-2\nu$ for the mean $\mu_E$ of $E$ satisfy \eqref{ab} with $q=a+b$, $r=b-a$, $b>0.6975m$, $a>0.495m$ and $r<a$.
For $s=\lfloor(m-b)/2\rfloor$ we have
\begin{equation}\label{budget}
 (t+1)R_t(E)\le\Gamma_E(s),\qquad
 b\bigl(\Gamma_E(s)+3/4-D\bigr)\le p-m^3/\sqrt{32}.
\end{equation}
\end{lemma}
\begin{proof}
For the lift $E$ in Proposition~\ref{lift} we first verify \eqref{trimmed-small}.
Since $t\ge3$ and $t+1\le\nu\le\lfloor0.05m\rfloor+1$, \eqref{gaps} and \eqref{holecost} yield $(t+1)R_t(E)\le\Gamma_E(\nu)\le0.016m^2$, so $R_t(E)\le2m/3$ and $3D\le4m<\nu(m-\nu)$.
For $\nu\le j<0.09m$ we have $j-t\ge0.026m>2$ and $m-j-t>0.886m>R_t(E)$.
Since $(j-t)(m-j-t)$ increases on $[0.05m,m/2]$, \eqref{holecost} yields
\[
 (j-t)(m-j-t)\ge0.026\cdot0.926m^2>m+0.016m^2\ge\diam E+3R_t(E).
\]
Thus \eqref{restorecrit} and complementation prove the inclusion in \eqref{trimmed-small} for $j$ and $m-j$.
For $\lceil0.09m\rceil\le j\le m-\lceil0.09m\rceil$ it follows from \eqref{large-orders} since $R_{\lfloor0.05m\rfloor}(E)\le R_t(E)$.

After reflection if necessary, the Farey neighbors $B/b<\mu_E/p<A/a$ satisfy $1\le a<b\le m-2\nu$.
Then $s\ge\nu$ and $\Gamma_E(s)\ge(t+1)R_t(E)\ge2D$ by \eqref{gaps}.
Thus $Q,W>0$ by \eqref{capdet}, and \eqref{qw} yields $(q/m)(1-q^2/(4m^2))<4p/m^3<0.71431$.
By \eqref{neighbors}, $q\ge m-2\nu+1\ge0.9m-1$.
Since $z(1-z^2/4)$ is concave on $[0.9-1/128,1.395]$ and exceeds $0.71431$ at both endpoints, $q>1.395m$.
Hence $0.6975m<q/2<b\le0.9m$, $a=q-b>0.495m$ and $r=b-a<0.405m<a$.

For the second inequality in \eqref{budget} let $x=\Gamma_E(s)+3/4-D\ge D+3/4$.
Replacing $p$ by $p-bx$ in \eqref{qw} decreases $Q$ by $2bx/q$ and $W$ by $bx/a$, so both remain nonnegative by \eqref{capdet} and $b<q$.
Since $m<q<2m$, the minimum in \eqref{curves} yields $16(p-bx)\ge2\sqrt2\,m^3$, proving \eqref{budget}.
\end{proof}

\begin{proposition}\label{major}
If $N\ge127$, then $f(p)\le N$.
If $N\ge256000^2$, then $f(p)=P(p)$.
\end{proposition}
\begin{proof}
For an admissible set of size $m\ge128$ with $T<m+0.433$ we first prove $T>m$.
Expanding $(1+0.433/m)^3$ for $m\ge128$ yields $4p/m^3=(T/m)^3/\sqrt2<1/\sqrt2+0.922/m<0.71431$.
In Lemma~\ref{gapbudget}, $t\ge3$ implies $\Gamma_E(s)\ge2D$ by \eqref{budget}, whence $4bD<4p-m^3/\sqrt2<0.922m^2$.
Thus $T>m$ and $D<0.331m$ since $b>0.6975m$.
If $N\ge127$ and $f(p)>N$, an extremal set has an admissible subset of size $m=N+1\ge128$ with $T<m$, a contradiction.
Hence $f(p)\le N$.

Let $N\ge256000^2$.
Assume to the contrary that $f(p)>P(p)$.
By Lemma~\ref{lower} and $f(p)\le N$ we have $P(p)=N-1$ and $f(p)=N$, so $T<N+0.433$ by Corollary~\ref{largeap}.
For an extremal set of size $m=N$ let $E,\nu,a,b,q,r,s,D$ be as in Lemma~\ref{gapbudget} and $\tau=m-b$.
By \eqref{trimmed-small}, $\delta_d\le D-1<0.331m$ in \eqref{bettertrim} for all pairs in \eqref{pairs}.
Since $s=\lfloor\tau/2\rfloor\ge\nu\ge6$ and $m-2s+1\ge b+1>0.6975m$, Lemma~\ref{smallgap} yields \eqref{obstruction}.

We verify the hypotheses of Proposition~\ref{arithmetic} for $q$.
Since $Q,W>0$ by \eqref{def}, \eqref{qw} and \eqref{obstruction}, \eqref{window} yields $|\sigma|<1.92$ in \eqref{XY}.
Thus $Y<3\cdot0.433/4+1.92/(4\sqrt2)<0.665$ and $Q+r^2/8\le mY+6<0.666m$ by \eqref{div}, so $r<2.31\sqrt m$.
Since $\tau=(1-1/\sqrt2)m-(\sigma+r)/2$ and $r^2/8-r/2=(r-2)^2/8-1/2$, \eqref{obstruction} implies
\[
 mY\ge Q+r^2/8-6\ge(1-1/\sqrt2)m-\sigma/2+r^2/8-r/2-4.5>(1-1/\sqrt2)m-6.
\]
Also $a>0.495m$ and $Q<0.666m$, so \eqref{div}, \eqref{qw} and \eqref{obstruction} yield
\[
 mX\ge V-4=W-\frac{rQ}{2a}-4
 \ge\tau-8.5-\frac{rQ}{2a}>(1-1/\sqrt2)m-3\sqrt m-10.
\]
Hence $Y>0.2915$ and $X>0.181$.
By Proposition~\ref{arithmetic} one of $q,q+1$ passes \eqref{test} at length $m$, so Lemma~\ref{farey} yields $P(p)\ge m$, a contradiction.
\end{proof}

\section{Choosing a progression center}\label{sec:centers}
\begin{proof}[Proof of Proposition~\ref{arithmetic}]
Let $m=N\ge256000^2$ and let $q$ satisfy the hypotheses of Proposition~\ref{arithmetic}.
For each $q_0\in\{q,q+1\}$ we vary $r$ to bring $c_*$ close to $\mathcal G_m$, with $q_0$ in place of $q$ in \eqref{ab}, \eqref{def} and \eqref{eq}.
Since $|q_0-\sqrt2\,m|<3$ and $p\ge m^3/\sqrt{32}$, we have $m<q_0<2m<p$.
Let $\ell=1$ for odd $q_0$, $\ell=2$ for $4\mid q_0$ and $\ell=4$ for $q_0\equiv2\pmod4$.
Let $n$ range over the odd positive integers coprime to $q_0$ for $\ell\in\{1,2\}$ and over all positive integers coprime to $q_0/2$ for $\ell=4$.
Let $r=\ell n$, $b=(q_0+r)/2$ and $a=q_0-b$.
Then $\gcd(b,q_0)=1$, since $2b\equiv n\pmod{q_0}$ for odd $q_0$, while for even $q_0$ the integer $b$ is odd and coprime to $q_0/2$.
For $r\le0.50\sqrt m$ we have $r<q_0<2m-r$, so $1\le a<b\le m$.

We compare the centers corresponding to multiples of $n$.
For $x\in\R$ let $[x]$ represent $x$ modulo one in $[-1/2,1/2)$.
Let $K_n$ be an inverse of $b$ modulo $q_0$ and $e_n=[pK_n/q_0-\ell n/4-m/2]$.
For any positive integer $d$ such that $dn$ also satisfies the conditions for $\ell$, we have
\begin{equation}\label{phaseunit}
 d e_{dn}-e_n\in\Z\quad(d\text{ odd}),\qquad d e_{dn}-e_n\in\tfrac12\Z\quad(d\text{ even}).
\end{equation}
Since $db-(q_0+\ell dn)/2=(d-1)q_0/2$, multiplication by $K_nK_{dn}$ yields $dK_{dn}\equiv K_n$ modulo $q_0$ for odd $d$ and modulo $q_0/2$ for even $d$.
Now
\[
 d e_{dn}-e_n\equiv \frac{p(dK_{dn}-K_n)}{q_0}+\frac{(1-d^2)\ell n}{4}+\frac{(1-d)m}{2}\pmod1,
\]
which proves \eqref{phaseunit} since $4\mid1-d^2$ for odd $d$ and $\ell=4$ for even $d$.

Assume to the contrary that neither $q$ nor $q+1$ passes \eqref{test}.
For $K=K_n$, \eqref{def} yields $e_n=[c_*-m/2]$, so a nearest $c\in\mathcal G_m=\Z+(m-1)/2$ satisfies $|c-c_*|=1/2-|e_n|$.
Consequently
\begin{equation}\label{necessary}
 |e_n|\le1/2-Q/(q_0+r)\qquad\text{if }r\le0.50\sqrt m\text{ and }V>r/2.
\end{equation}
Otherwise $2b|c-c_*|<Q$, so \eqref{eq} yields $u,v\ge Q/2-b|c-c_*|>0$ and $w\ge V-r/2>0$.
Thus $q_0$ would pass \eqref{test}, a contradiction.

Replacing $q$ by $q+1$ in \eqref{XY} decreases $X$ and increases $Y$ by $1/(4\sqrt2)$.
For $r\le0.50\sqrt m$ we have $q_0+r<1.415m$ and $V>(0.181-1/(4\sqrt2))m>r/2$ by \eqref{div}.
For $q_0=q$ and $r\le0.26\sqrt m$, \eqref{div} yields $Q>(0.2915-0.26^2/8)m>0.200(q_0+r)$.
For $q_0=q+1$ and $r\le0.50\sqrt m$ we obtain $Q>(0.2915+1/(4\sqrt2)-0.50^2/8)m>0.306(q_0+r)$.
Hence \eqref{necessary} implies
\begin{equation}\label{phasebounds}
 |e_n|<0.300\quad(q_0=q,\ \ell n\le0.26\sqrt m),\qquad
 |e_n|<0.194\quad(q_0=q+1,\ \ell n\le0.50\sqrt m).
\end{equation}

We define $q_0,s,\alpha_n$ as follows, with $h\in\{5,7\}$ satisfying $h\nmid q$ in Case 2 since $35\nmid q$.
\[
\begin{array}{|c|l|c|c|c|}\hline
 &\text{condition}&q_0&\alpha_n&s\\ \hline
 1&3\nmid q+1&q+1&e_n&3\\ \hline
 2&3\mid q+1,\ 35\nmid q&q&[4e_{3hn}]&3\\ \hline
 3&3\mid q+1,\ 35\mid q&q+1&[6e_{35n}]&5\\ \hline
\end{array}
\]
An index $n$ is \emph{allowed} if it satisfies the conditions for $\ell$, with the additional requirement that $n$ be odd in Case 1.
For allowed $n$, $3hn$ is allowed in Case 2 since $\gcd(3h,q)=1$, and $35n$ is allowed in Case 3 since $\gcd(35,q+1)=1$.
Let $U=\sqrt m/165$ in Case 2 and $U=\sqrt m/140$ otherwise, halving $U$ if even indices are allowed.
For allowed $n\le U$ we have $\ell n\le4\sqrt m/140$ in Case 1, $3h\ell n\le42\sqrt m/165$ in Case 2 and $35\ell n\le70\sqrt m/140$ in Case 3, as required in \eqref{phasebounds}.

For every allowed $n\le U$ we claim that
\begin{equation}\label{alphabound}
 |\alpha_n|<1/(s+1).
\end{equation}
In Case 1 this follows from $0.194<1/4$.
In Case 2 let $x=|e_{3hn}|$.
By \eqref{phaseunit} and \eqref{phasebounds}, $x<0.3$, $|[3x]|=|e_{hn}|<0.3$ and $|[hx]|=|e_{3n}|<0.3$.
Thus $|[3x]|<0.3$ forces $x<0.1$ or $7/30<x<0.3$.
In the first case $hx<0.7$, so $x<0.3/h\le0.06$.
In the second $14/15<4x<1.2$.
Hence $|\alpha_n|=|[4x]|<1/4$.

In Case 3 let $x=|e_{35n}|$.
By \eqref{phaseunit} and \eqref{phasebounds}, $x<0.194$, $|[5x]|=|e_{7n}|<0.194$ and $|[7x]|=|e_{5n}|<0.194$.
If $x<0.194/5$, then $7x<1/2$, so $x<0.194/7$.
Otherwise $|[5x]|<0.194$ implies $0.806/5<x<0.194$, whence $0.96<6x<1.164$.
Thus $|\alpha_n|=|[6x]|<1/6$, proving \eqref{alphabound}.

For allowed $d,n$ with $dn\le U$ we have
\begin{equation}\label{alphacong}
 d\alpha_{dn}-\alpha_n\in\Z,\qquad 4q_0\alpha_n\in\Z\setminus\{0\}.
\end{equation}
Indeed, \eqref{phaseunit} yields the congruence since $d$ is odd in Case 1 and the factors $4$ and $6$ in Cases 2 and 3 send $\tfrac12\Z$ into $\Z$.
For each $e_n$ we have $e_n-pK_n/q_0\in\tfrac14\Z$ and $\gcd(pK_n,q_0)=1$.
Thus $4q_0e_n\in\Z$ and $je_n\notin\Z$ for $j\in\{1,4,6\}$, since otherwise $q_0\mid4j$ with $q_0>24$.
Hence $4q_0\alpha_n\in\Z\setminus\{0\}$ in all three cases.

An allowed index $d$ is a \emph{multiplier} if $d\alpha_{dn}=\alpha_n$ for every allowed $n$ with $dn\le U$.
For allowed $d,n$ with $d\le s$ and $dn\le U$, \eqref{alphacong} and \eqref{alphabound} yield $d\alpha_{dn}-\alpha_n\in\Z$ and $|d\alpha_{dn}-\alpha_n|<(d+1)/(s+1)\le1$.
Thus $s$ and, when allowed, $2$ are multipliers, as are their powers by iteration.
In Case 2, for allowed $n$ with $3hn\le U$, the multiplier $3$ and \eqref{alphacong} with $d=h$ yield $h\alpha_{hn}-\alpha_n=3(h\alpha_{3hn}-\alpha_{3n})\in3\Z$.
By \eqref{alphabound}, $|h\alpha_{hn}-\alpha_n|<(h+1)/4\le2$, so $3h\alpha_{3hn}=h\alpha_{hn}=\alpha_n$ and $3h$ is a multiplier.

Let $k=\max\{67,\lfloor24(m/10^{10})^{1/4}\rfloor\}$.
We prove $v\alpha_v=\alpha_1$ for every odd prime $v\le k$ with $v\nmid q_0$.
Then $v$ is allowed and $k\le\sqrt m/330\le U$ since $\sqrt m\ge256000$.
By \eqref{alphabound}, $|v\alpha_v-\alpha_1|<(k+1)/(s+1)$.
For each multiplier $d$ with $dk\le U$, \eqref{alphacong} yields $v\alpha_v-\alpha_1=d(v\alpha_{dv}-\alpha_d)\in d\Z$.

Suppose first that $k=67$.
If even indices are allowed, $8k\le U$ and the coprime multipliers $8,s$ imply $8s\mid v\alpha_v-\alpha_1$.
If only odd indices are allowed, the multipliers $27$ in Case 1, $9$ and $3h$ in Case 2, and $25$ in Case 3 satisfy $dk\le U$, since $27\cdot67<256000/140$ and $21\cdot67<256000/165$.
In Case 2, $\operatorname{lcm}(9,3h)=9h$.
In each case $v\alpha_v-\alpha_1$ has a divisor exceeding $68/(s+1)$, so $v\alpha_v=\alpha_1$.

For $k>67$ we have $k(k+1)\le0.00576\sqrt m(1+1/68)<0.00585\sqrt m$.
Let $d$ be the smallest power of $2$ at least $(k+1)/(s+1)$ if even indices are allowed, and the smallest such power of $s$ otherwise.
Then $dk<2k(k+1)/(s+1)<\sqrt m/330$ in the first case and $dk<sk(k+1)/(s+1)<\sqrt m/165$ in the second.
Thus $dk\le U$ and $d\mid v\alpha_v-\alpha_1$ with $|v\alpha_v-\alpha_1|<d$, so $v\alpha_v=\alpha_1$.

Let $k\#$ denote the product of the primes at most $k$.
For each odd prime $v\le k$ with $v\nmid q_0$, $4q_0\alpha_1=v(4q_0\alpha_v)\in v\Z$ by \eqref{alphacong}.
All other primes in $k\#$ divide $2q_0$.
Since $0<|\alpha_1|<1/4$, $q_0<2m$ and $24(m/10^{10})^{1/4}<k+1$,
\begin{equation}\label{primorial}
 k\#\le2q_0|4q_0\alpha_1|<8m^2<8\cdot10^{20}\bigl((k+1)/24\bigr)^8.
\end{equation}
For $67\le k\le70$ the right side of \eqref{primorial} is less than $5\cdot10^{24}<67\#$.
For $71\le k\le82$ it is less than $2\cdot10^{25}<71\#$ and for $83\le k\le253$ less than $2\cdot10^{29}<83\#$.
Thus $k\ge254$.

For $k\ge254$ we bound $k\#$ from below using $\binom{k}{j}$ with $j=\lfloor k/2\rfloor$.
For each prime $v\le k$, the exponent of $v$ in $\binom{k}{j}$ is
\[
 \sum_{\substack{i\ge1\\v^i\le k}}
 \left(\left\lfloor\frac{k}{v^i}\right\rfloor-
 \left\lfloor\frac{j}{v^i}\right\rfloor-
 \left\lfloor\frac{k-j}{v^i}\right\rfloor\right)
 \le\lfloor\log_v k\rfloor,
\]
since each summand is zero or one.
Thus $\binom{k}{j}$ divides $\operatorname{lcm}(1,\ldots,k)$, in which only primes $v\le\sqrt k$ can have exponent greater than one and each prime power is at most $k$.
Since $\binom{k}{j}$ is the largest summand in the binomial expansion of $(1+1)^k$, we have $2^k/(k+1)\le\binom{k}{j}\le(k\#)k^{\sqrt k}$.
Hence
\[
 \log(k\#)\ge k\log2-\log(k+1)-\sqrt k\log k
 >\log(8\cdot10^{20})+8\log((k+1)/24).
\]
Indeed the difference in the strict inequality exceeds $15$ at $k=254$ and has derivative $\log2-9/(k+1)-(\log k+2)/(2\sqrt k)>0$ for $k\ge254$, since both subtracted functions decrease.
This contradicts \eqref{primorial} and proves Proposition~\ref{arithmetic}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{lower} yields $P(p)\ge N-1$, while Lemma~\ref{farey} and \eqref{curves} imply $m\le T$ for every admissible progression of length $m\ge2$.
Thus $P(p)\le N$, and by Proposition~\ref{major} we have $N-1\le P(p)\le f(p)\le N$ for $N\ge127$ and $f(p)=P(p)\in\{N-1,N\}$ for $N\ge256000^2$.
Since $N\le T<N+1$, we have $0\le T-f(p)<2$ for $N\ge127$, proving the asymptotic formula.
\end{proof}

\section{The size and structure of extremal sets}\label{sec:extreme}

For $m\in\{N-1,N\}$ and $q\in\Z$ let $\theta,\sigma,X,Y$ be as in \eqref{XY}.
The correction in \eqref{rounded} comes from maximizing the smaller of $X$ and $Y/2$.
Indeed,
\[
 X=\frac{T-m}{2}-\frac{q-\sqrt2\,T}{4\sqrt2},\qquad
 \frac Y2=\frac{T-m}{2}+\frac{q-\sqrt2\,T}{8\sqrt2}.
\]
The minimum increases up to $q=\sqrt2\,T$ and decreases thereafter.
Comparing the integers $\lfloor\sqrt2\,T\rfloor$ and $\lceil\sqrt2\,T\rceil$ yields
\begin{equation}\label{optimization}
 \max_{q\in\Z}\min\{X,Y/2\}=\frac{T_0-m}{2}.
\end{equation}

The next lemma bounds the gaps in a lift of an admissible set in terms of the maximum in \eqref{optimization}.

\begin{lemma}\label{uppergaps}
For every sufficiently large prime $p$ and every admissible $S\subseteq\F$ of size $m\in\{N-1,N\}$, some nonzero dilate of $S$ has a lift $E$ such that, with $\Gamma_E$ as in \eqref{gaps},
\begin{equation}\label{upperweight}
 \Gamma_E(\lfloor m/20\rfloor)\le \frac{m(T_0-m)}2+O(\sqrt m).
\end{equation}
The implied constant is independent of $S$ and $p$.
\end{lemma}
\begin{proof}
We first bound $R_t(E)$ for the lift $E$ and the integer $t$ in Lemma~\ref{gapbudget}.
Since $0\le T-m<2$, for $m\ge600$ we have $4p/m^3=(T/m)^3/\sqrt2<(1+2/600)^3/\sqrt2<0.71431$.
Let $E,\nu,t,D,a,b,q,r,s$ be as in Lemma~\ref{gapbudget} for $S$.
Since $t\ge3$, \eqref{budget} yields $\Gamma_E(s)\ge2D$ and
\[
 \frac b2\Gamma_E(s)\le p-\frac{m^3}{\sqrt{32}}
 =\frac{T^3-m^3}{\sqrt{32}}=O(m^2).
\]
Since $b>0.6975m$, we obtain $\Gamma_E(s)=O(m)$, so $D=2R_t(E)\le 2\Gamma_E(s)/(t+1)=O(1)$ by $t+1>0.024m$.

We next show that $q=\sqrt2\,m+O(1)$.
Since $b\le m-2\nu$, we have $s=\lfloor(m-b)/2\rfloor\ge\nu=\lceil m/20\rceil$.
By \eqref{capdet} and $\Gamma_E(s)\ge2D$, the numbers $Q,W$ in \eqref{qw} are positive.
On each of the two intervals in \eqref{curves} the concave function on the right lies above the chord joining its endpoint values.
The values at $m$ and $2m$ exceed $2\sqrt2\,m^3$ by positive constant multiples of $m^3$.
Thus $16p-2\sqrt2\,m^3\ge c_1m^2|q-\sqrt2\,m|$ for some absolute $c_1>0$.
Since $16p=2\sqrt2\,T^3$, we obtain $\sigma=O(1)$.

We now estimate $\Gamma_E(s)$ using both inequalities in \eqref{capdet}.
Since $0\le\theta<2$ and $\sigma=O(1)$ in \eqref{XY}, the denominator $4(m+\sigma/\sqrt2)$ in \eqref{expansion} is asymptotic to $4m$.
Thus $V=mX+O(1)$ and $Q=mY-r^2/8+O(1)$, uniformly for the two possible values of $m$.
Since $Y=O(1)$ and $Q>0$, we have $r=O(\sqrt m)$ and $Q=O(m)$.
Hence $W=V+rQ/(2a)=mX+O(\sqrt m)$ by \eqref{qw} and $a>0.495m$.
By \eqref{capdet},
\[
 \Gamma_E(\lfloor m/20\rfloor)\le\Gamma_E(s)
 \le\min\{Q/2,(a/b)W\}+D-3/4.
\]
Since $0<a/b<1$, $W>0$ and $D=O(1)$, we obtain $\Gamma_E(s)\le m\min\{X,Y/2\}+O(\sqrt m)$.
The implied constant is absolute, so \eqref{optimization} yields \eqref{upperweight}.
\end{proof}

For the converse construction we need an integer or half-integer center close to $c_*$ in \eqref{def}.
We use a periodic function which is positive precisely within a prescribed distance of an integer.
For $0<\delta<1/2$ and $x\in\R$ let
\begin{equation}\label{tent}
 g_\delta(x)=\max\left\{0,1-\frac{\min_{j\in\Z}|x-j|}{\delta}\right\}
 =\delta+\sum_{h\in\Z\setminus\{0\}}\frac{\sin^2(\pi h\delta)}{\delta\pi^2h^2}e(hx).
\end{equation}
Integration of $g_\delta(y)e(-hy)$ on $[-\delta,0]$ and $[0,\delta]$ yields the series in \eqref{tent}, which converges absolutely.
For any positive integer $n$, averaging the symmetric partial sums of orders $0,\ldots,n-1$ amounts to integrating $g_\delta(x-y)n^{-1}|\sum_{j=0}^{n-1}e(jy)|^2$ over $-1/2\le y\le1/2$, by expansion of the square.
The kernel has integral one by orthogonality and is at most $1/(n\sin^2(\pi y))$ for $y\ne0$, so continuity implies convergence to $g_\delta(x)$.

\begin{lemma}\label{closecenter}
Let $p$ be a sufficiently large prime, let $m\in\{N-1,N\}$ and let $q$ be an integer with $|q-\sqrt2\,T|\le1$.
There exist $a,b,r$ satisfying \eqref{ab}, an inverse $K$ of $b$ modulo $q$ and a center $c\in\mathcal G_m$ such that $r\le4q^{2/5}$ and $|c-c_*|<q^{-1/100}$, where $c_*$ is defined in \eqref{def}.
\end{lemma}
\begin{proof}
We express the inverses of the possible denominators $b$ as products modulo $q$ in order to use Lemma~\ref{bilinear}.
Let $\ell=1$ for odd $q$, $\ell=2$ for $4\mid q$ and $\ell=4$ for $q\equiv2\pmod4$.
Let $n=\lfloor q^{1/5}\rfloor$ and $I=\{u\in\Z:1\le u\le n,\ u\equiv1\pmod4,\ \gcd(u,q)=1\}$.
For $u,v\in I$ let $r=\ell uv$, $b=(q+r)/2$ and $a=q-b$.
Since $q=\sqrt2\,m+O(1)$ and $r\le4q^{2/5}$, we have $1\le a<b\le m$.
For odd $q$, $(q+\ell)/2=(q+1)/2$ is coprime to $q$.
For even $q$, $(q+\ell)/2$ is odd and coprime to $q/2$, since it differs from $q/2$ by one when $4\mid q$ and by two when $q\equiv2\pmod4$.
Since $uv$ is odd, $b\equiv uv(q+\ell)/2\pmod q$, so $\gcd(b,q)=1$ and \eqref{ab} holds.
Let $k$ be an inverse of $(q+\ell)/2$ modulo $q$, and let $\bar u,\bar v$ denote the inverses of $u,v$ modulo $q$.
Then $K=k\bar u\bar v$ is an inverse of $b$, and $uv\equiv1\pmod4$ implies
\begin{equation}\label{phases}
 c_*-\frac{m-1}2\equiv x_{u,v}:=\frac{pk\bar u\bar v}{q}-\frac\ell4-\frac{m-1}2\pmod1.
\end{equation}

We first estimate $|I|$ to normalize the sum over the ordered pairs $(u,v)\in I^2$.
If $q$ has $j$ distinct odd prime divisors, the inclusion-exclusion principle yields
\[
 |I|=\frac n4\prod_{\substack{d\mid q\\d\ {\rm odd\ prime}}}(1-1/d)+O(2^j)
      =q^{1/5+o(1)}.
\]
For each odd divisor $d$ of $q$ the conditions $d\mid u$ and $u\equiv1\pmod4$ specify a single residue class modulo $4d$.
The product is at least $2^{-j}$, and $2^j=q^{o(1)}$ since $q\ge j!$ and $j!\ge(j/2)^{\lfloor j/2\rfloor}$ for $j\ge2$.

For each integer $1\le h\le n$ we estimate the average of $e(hx_{u,v})$ over $I^2$.
Let $d=\gcd(h,q)$ and $q'=q/d$.
Since $d\le n\le q^{1/5}$, we have $q'\ge q^{4/5}>n$.
By the definition of $d$, $\gcd(h/d,q')=1$.
Since $q<p$ and $k$ is invertible modulo $q$, we have $\gcd(pk,q)=1$ and hence $\gcd((h/d)pk,q')=1$.
Every element of $I$ is coprime to $q'$, and $\bar u,\bar v$ in \eqref{phases} are also inverses modulo $q'$.
The shift $-\ell/4-(m-1)/2$ in \eqref{phases} is independent of $u,v$.
By Lemma~\ref{bilinear} with modulus $q'$ and multiplier $(h/d)pk$,
\[
 \begin{aligned}
 \frac1{|I|^2}\left|\sum_{u,v\in I}e(hx_{u,v})\right|
 &=\frac1{|I|^2}\left|\sum_{u,v\in I}e\left(\frac{(h/d)pk\bar u\bar v}{q'}\right)\right|\\
 &\ll\frac{n^2(\log q')^4}{|I|^2}\left(\frac{n^2}{\sqrt{q'}}+\frac{\sqrt{q'}}{n^3}\right)^{1/9}
 \le q^{-1/90+o(1)}h^{1/18}.
 \end{aligned}
\]
Indeed, $n^2/\sqrt{q'}\le q^{-1/10}\sqrt d$, $\sqrt{q'}/n^3=O(q^{-1/10})$ and $n^2(\log q')^4/|I|^2\le q^{o(1)}$ uniformly for $1\le h\le n$.

Let $\delta=q^{-1/100}$, so $0<\delta<1/2$ for sufficiently large $q$.
We show that some $x_{u,v}$ is within $\delta$ of an integer.
In \eqref{tent} the factor of $e(hx)$ for $h\ne0$ is at most $\min\{\delta,1/(\delta h^2)\}$.
The averages for $h$ and $-h$ are complex conjugates.
Splitting the sum for $1\le h\le n$ at $1/\delta$ yields
\[
 \sum_{h=1}^n h^{1/18}\min\{\delta,1/(\delta h^2)\}
 \le\delta\sum_{1\le h\le1/\delta}h^{1/18}
 +\delta^{-1}\sum_{h>1/\delta}h^{-35/18}
 \ll\delta^{-1/18}.
\]
For $|h|>n$ the absolute value of the average is at most one, so these frequencies contribute at most $2\delta^{-1}\sum_{h>n}h^{-2}=O(1/(\delta n))$.
Consequently
\[
 \frac1{|I|^2}\sum_{u,v\in I}g_\delta(x_{u,v})
 =\delta+O\left(q^{-1/90+o(1)}\delta^{-1/18}+\frac1{\delta n}\right)
 =\delta+o(\delta).
\]
Indeed, after division by $\delta=q^{-1/100}$ the two error estimates are $q^{-1/1800+o(1)}$ and $O(q^{-9/50})$.
Thus $g_\delta(x_{u,v})>0$ for some pair $(u,v)\in I^2$.
For this pair, \eqref{phases} yields a center $c\in\Z+(m-1)/2$ with $|c-c_*|<\delta$.
\end{proof}

We now show how much the elements of a progression can be moved without losing admissibility.

\begin{lemma}\label{perturb}
There exists an absolute constant $c_2>0$ with the following property.
For every sufficiently large prime $p$ and each $m\in\{N-1,N\}$ there are $m$ consecutive integers $x_1<\cdots<x_m$ such that whenever $t_1\le\cdots\le t_m$ are integers satisfying
\begin{equation}\label{moves}
 \sum_{i=1}^m |t_i|\le \frac{m(T_0-m)}2-c_2m^{99/100},
\end{equation}
the residues of $x_1+t_1,\ldots,x_m+t_m$ form an admissible set of size $m$.
\end{lemma}
\begin{proof}
Let $q$ attain the maximum in \eqref{optimization}, so $|q-\sqrt2\,T|\le1$.
Let $a,b,r,K,c$ be as in Lemma~\ref{closecenter} and let $x_i=c+i-(m+1)/2$ for $1\le i\le m$.
Since $\theta,\sigma$ in \eqref{XY} are bounded and $r\le4q^{2/5}$, \eqref{expansion} yields $V=mX+O(1)$ and $Q=mY+O(m^{4/5})$.
For $z=c-c_*$ as in \eqref{def} we have $|z|<q^{-1/100}$.
Since $q\sim\sqrt2\,m$ and $a<b\le m$, we have $b|z|=O(m^{99/100})$ and $r|z|=O(m^{39/100})$.
Thus \eqref{eq} and \eqref{optimization} imply
\[
 \min\{u,v,w\}=m\min\{X,Y/2\}+O(m^{99/100})
 =\frac{m(T_0-m)}{2}+O(m^{99/100}).
\]
For $c_2$ larger than the absolute implied constant, each of $u,v,w$ exceeds the right side of \eqref{moves}.

Suppose that \eqref{moves} holds and let $h=\sum_{i=1}^m|t_i|$, so $\min\{u,v,w\}>h\ge0$.
The proof of Lemma~\ref{farey} yields $\dist{dc}>\Phi_m(d)+h$ for $1\le d\le m$.
Indeed, let $B=(bK-1)/q$ and $A=K-B$.
For any integer $k$, either $(d,k)$ or $(-d,-k)$ has the form $i(b,B)+j(-a,-A)$ with integers $i,j\ge0$ as in the proof of Lemma~\ref{farey}.
The lower bound for $|dc-kp|-\Phi_m(d)$ is $u$ if $i>j$, $w$ if $i=j$, $v$ if $j>i=0$ and $w+v$ if $j>i\ge1$.
All four bounds exceed $h$.
For subsets $J,J'\subseteq\{1,\ldots,m\}$ with $|J|-|J'|=d>0$, the difference $\sum_{i\in J}x_i-\sum_{i\in J'}x_i$ lies in $[dc-\Phi_m(d),dc+\Phi_m(d)]$ by the calculation leading to \eqref{ap}.
Replacing $x_i$ by $x_i+t_i$ changes the difference by at most $\sum_{i\in J\setminus J'}|t_i|+\sum_{i\in J'\setminus J}|t_i|\le h$.
Thus the two sums remain distinct modulo $p$.
Since $t_1\le\cdots\le t_m$ and $h<m$ by \eqref{moves} and $T_0\le T<m+2$, the perturbed integers are strictly increasing and lie in $[x_1-m,x_m+m]$.
This interval has diameter $3m-1<p$ for sufficiently large $p$, so reduction modulo $p$ is injective on its integer points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{extreme}]
We first bound $f(p)$ in terms of $T_0$.
Let $m=f(p)\in\{N-1,N\}$ by Theorem~\ref{main}.
For $S\in\mathcal M(p)$ let $E$ be a lift as in Lemma~\ref{uppergaps}.
Since $\Gamma_E(\lfloor m/20\rfloor)\ge0$, division of \eqref{upperweight} by $m/2$ yields $m\le T_0+O(m^{-1/2})$.
If $m=N$, then $T_0\le T<m+1$.
If $m=N-1$, no admissible progression of length $N$ exists, so the zero displacements cannot satisfy \eqref{moves} at length $N$.
Hence $N(T_0-N)/2<c_2N^{99/100}$ in this case, or $T_0<m+1+2c_2N^{-1/100}$.
Since $m\sim N\sim T$, the asserted bounds for $f(p)$ follow.

We next bound $D(p)$ in terms of the gaps of a lift.
By Lemma~\ref{uppergaps} there is an absolute constant $c_3>0$ such that for each $S\in\mathcal M(p)$ a nonzero dilate of $S$ has a lift $E=\{f_1<\cdots<f_m\}$ with
\[
 \Gamma_E(\lfloor m/20\rfloor)\le B,\qquad
 B=\frac{m(T_0-m)}2+c_3\sqrt m=O(m).
\]
Let $h$ be the minimum number of elements of $E$ not contained in an interval of $m$ consecutive integers.
If $1\le k\le\min\{h,\lfloor m/20\rfloor\}$, then $f_{i+m-k}-f_i\ge m$ for $1\le i\le k$, since otherwise $m-k+1$ elements would lie in such an interval.
There are $m-k$ consecutive differences from $f_i$ to $f_{i+m-k}$, so the sum of the corresponding gaps in \eqref{gaps} is at least $k$.
Summing over $i$ yields
\[
 k^2\le\sum_{i=1}^k\sum_{j=i}^{i+m-k-1}g_j
 =\sum_{j=1}^{m-1}\min\{j,m-j,k\}g_j=\Gamma_E(k)\le B,
\]
where $g_j$ is counted for $\max\{1,j-m+k+1\}\le i\le\min\{j,k\}$.
If $h\ge\lfloor m/20\rfloor$, then $k=\lfloor m/20\rfloor$ yields $k^2\le B=O(m)$, a contradiction for large $m$.
Thus $h^2\le B$ by setting $k=h$ when $h>0$.
Reducing an interval attaining this minimum modulo $p$ and undoing the dilation yields a progression of length $m$ containing at least $m-h$ elements of $S$.
Since the bound is uniform in $S$, we obtain $D(p)\le\sqrt B$.

We count the possible gaps $g_i$ with weights $w_i$ as in \eqref{gaps}.
For $w_i\ge\lfloor m/20\rfloor$, the sum of the $g_i$ is at most $B/\lfloor m/20\rfloor=O(1)$.
For each such gap we record its index $i$ exactly $g_i$ times, so there are at most $m^{O(1)}$ possible lists.
The other gaps correspond to an ordered pair of partitions.
For $1\le j<\lfloor m/20\rfloor$, the first partition has $g_j$ parts of size $j$ and the second has $g_{m-j}$ parts of size $j$.
There are no larger parts, and the sum of the sizes of the two partitions is $\sum_{1\le j<\lfloor m/20\rfloor}j(g_j+g_{m-j})\le B$.
The two partitions and the list of indices determine all the gaps.
There are at most $p(p-1)$ choices for $f_1\bmod p$ and the nonzero dilation factor.
These data determine $S$ by successive addition of $1+g_i$ modulo $p$ followed by the inverse dilation, although a set may admit several such choices.
Since $p=O(m^3)$, it follows that
\[
 |\mathcal M(p)|\le m^{O(1)}\sum_{\substack{i,j\ge0\\i+j\le B}}\mathsf p(i)\mathsf p(j).
\]
For $i+j\le B$, Lemma~\ref{partition} and $\sqrt i+\sqrt j\le\sqrt{2B}$ imply
\[
 \log\bigl(\mathsf p(i)\mathsf p(j)\bigr)
 \le \pi\sqrt{2/3}\,(\sqrt i+\sqrt j)+O(\log m)
 \le 2\pi\sqrt{B/3}+O(\log m).
\]
Since there are at most $(\lfloor B\rfloor+1)^2$ pairs of sizes, $\log|\mathcal M(p)|\le2\pi\sqrt{B/3}+O(\log m)$.

For the lower bounds let $B_0=\max\{0,m(T_0-m)/2-c_2m^{99/100}\}$ with $c_2$ as in Lemma~\ref{perturb}.
We show that $D(p)\ge\lfloor\sqrt{B_0}\rfloor$ and $|\mathcal M(p)|\ge\mathsf p(\lfloor B_0/2\rfloor)^2$.
Both inequalities hold for $B_0=0$ because $\mathcal M(p)$ is nonempty.
Suppose $B_0>0$ and let $x_1,\ldots,x_m$ be as in Lemma~\ref{perturb}.

We first prove that $D(p)\ge h$, where $h=\lfloor\sqrt{B_0}\rfloor$.
This is immediate if $h=0$, so suppose $h\ge1$.
Let $t_i=0$ for $1\le i\le m-h$ and $t_i=h$ for $m-h<i\le m$.
Since $\sum_{i=1}^m|t_i|=h^2\le B_0$, Lemma~\ref{perturb} yields a set in $\mathcal M(p)$ which is a translate of the residues of
\[
 \{1,\ldots,m-h\}\cup\{m+1,\ldots,m+h\}.
\]
Translation by $1-x_1$ sends the constructed extremal set to this union modulo $p$ and permutes the family of all progressions of length $m$.
Since translation preserves intersection sizes, it suffices to show that each such progression contains at most $m-h$ residues from the union.
Assume to the contrary that the intersection has more than $m-h$ elements.
Since $h=O(\sqrt m)$, we have $3h+1<m$ for large $m$.
Thus more than $\lceil m/2\rceil$ entries of the progression lie in the union.
Two of these entries are consecutive in the progression, since at most $\lceil m/2\rceil$ positions can be pairwise nonconsecutive.
Let $d$ be the representative of the second entry in $[1,m+h]_{\Z}$ minus that of the first.
Then $1\le|d|\le m+h-1$ and $d$ represents the common difference modulo $p$.
For any two intersection points the difference of their representatives equals $d$ times the difference of their positions.
Indeed, the two quantities are congruent modulo $p$ and differ by at most $m(m+h-1)<p$.
If $|d|\ge2$, the number of intersection points is at most $1+(m+h-1)/2<m-h$.
If $|d|=1$, all intersection points lie in an interval of $m$ consecutive integers.
Such an interval contains the entire gap of $h$ integers if it intersects both blocks, and each block has at most $m-h$ elements.
In either case the intersection has at most $m-h$ elements, a contradiction.
Thus $D(p)\ge h$.

We construct distinct extremal sets from ordered pairs of partitions of $k=\lfloor B_0/2\rfloor$.
For each pair, the negative entries of $(t_1,\ldots,t_m)$ are the negatives of the parts of the first partition and the positive entries are the parts of the second.
We complete the list with zeros and arrange it in nondecreasing order.
This is possible since the two partitions together have at most $2k\le B_0<m$ parts.
The sum of the absolute values is $2k$, so Lemma~\ref{perturb} yields an extremal set.
The same $x_1,\ldots,x_m$ serve for every pair, and all perturbed integers lie in $[x_1-m,x_m+m]$.
Since $3m-1<p$, each residue has at most one representative in this interval.
Ordering the representatives and subtracting $x_i$ at position $i$ recovers $t_i$, hence both partitions in their original order.
This also covers $k=0$, when both partitions are empty.
Consequently $|\mathcal M(p)|\ge\mathsf p(k)^2$.
By Lemma~\ref{partition} and $0\le B_0-2k<2$, we obtain $\log|\mathcal M(p)|\ge2\pi\sqrt{B_0/3}-O(\log m)$.

We compare the upper and lower bounds, including the case $B_0=0$.
By the definitions of $B$ and $B_0$ and the bounds for $D(p)$,
\[
 0\le B-B_0\le c_3\sqrt m+c_2m^{99/100},\qquad
 B_0-2\sqrt{B_0}\le\lfloor\sqrt{B_0}\rfloor^2\le D(p)^2\le B.
\]
Hence $D(p)^2=m(T_0-m)/2+O(m^{99/100})$ since $B_0\le B=O(m)$.
Both $D(p)$ and $\sqrt3\log|\mathcal M(p)|/(2\pi)$ lie between $\sqrt{B_0}-O(\log m)$ and $\sqrt B+O(\log m)$.
Since $\sqrt B-\sqrt{B_0}\le\sqrt{B-B_0}=O(m^{99/200})$, we obtain $\log|\mathcal M(p)|=2\pi D(p)/\sqrt3+O(m^{99/200})$.
Dividing the estimate for $D(p)^2$ by $m/2$ and using $m=f(p)\sim T$ proves both assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{distribution}]
We first show that $(\operatorname{frac}(T),\operatorname{frac}(\sqrt2\,T))$ is uniformly distributed in the unit square as $p$ runs through the primes.
For integers $h,k$ not both zero, let $\alpha=(h+k\sqrt2)(4\sqrt2)^{1/3}$.
Since $\sqrt2$ is irrational, $\alpha\ne0$, and $hT+k\sqrt2\,T=\alpha p^{1/3}$.
By Lemma~\ref{primepowers} the mean of $e(hT+k\sqrt2\,T)$ over primes $p\le x$ tends to $\int_0^1e(y)\,dy=0$ as $x\to\infty$.
Thus the mean of any trigonometric polynomial in the two variables tends to its integral over the square.
By the absolutely convergent series \eqref{tent}, the same holds for products of translates of $g_\delta$ in the two variables.
For $\delta=1/n$ with an integer $n\ge3$, the translates by $j/n$, $0\le j<n$, sum to one.
On the unit square, the sum of the products supported in a rectangle bounds its indicator from below, and the sum over all products whose supports intersect the rectangle bounds it from above.
The two sums differ only within $2/n$ of the boundary modulo one, so their integrals differ by $O(1/n)$.
Letting $n\to\infty$ proves uniform distribution.

We next compute the joint distribution of $\operatorname{frac}(T_0)$ and $T-T_0$.
For $0\le y\le1$ let $v(y)=\min\{y,2-2y\}/(4\sqrt2)$, so $T-T_0=v(\operatorname{frac}(\sqrt2\,T))$ by \eqref{rounded}.
For $0\le t\le1/(6\sqrt2)$ the set of $y$ with $v(y)\le t$ is $[0,4\sqrt2\,t]\cup[1-2\sqrt2\,t,1]$, of length $6\sqrt2\,t$.
For each $y$ the translation $u\mapsto\operatorname{frac}(u-v(y))$ preserves length modulo one.
Thus the map $(u,y)\mapsto(\operatorname{frac}(u-v(y)),v(y))$ sends uniform measure on the unit square to the joint distribution of $(U,V)$.
The inverse image of each rectangle has boundary contained in finitely many line segments, so uniform distribution on the square implies convergence in distribution of $(\operatorname{frac}(T_0),T-T_0)$ to $(U,V)$.

The primes with $f(p)\ne\lfloor T_0\rfloor$ have relative density zero.
Indeed, by Theorem~\ref{extreme}, for every $0<\varepsilon<1/2$ all sufficiently large such primes satisfy $\operatorname{frac}(T_0)\le\varepsilon$ or $\operatorname{frac}(T_0)\ge1-\varepsilon$.
The two intervals together have limiting probability $2\varepsilon$, which tends to zero with $\varepsilon$.
For primes with $f(p)=\lfloor T_0\rfloor$ we have $T-f(p)=\operatorname{frac}(T_0)+T-T_0$ and $2D(p)^2/f(p)=\operatorname{frac}(T_0)+O(T^{-1/100})$ by Theorem~\ref{extreme}.
The exceptional primes have limiting probability zero, and the error tends to zero as $p\to\infty$.
Thus the limiting pair is $(U+V,U)$.

For sufficiently large primes $f(p)=N-1$ if and only if $T-f(p)\ge1$ by Theorem~\ref{main}.
Since $U+V$ has no point mass at one, the relative density is the probability that $U+V\ge1$.
For $0\le v\le1/(6\sqrt2)$ the probability that $U\ge1-v$ is $v$, so independence yields the mean of $V$, namely $1/(12\sqrt2)$.
The complementary density follows from Theorem~\ref{main}.
Finally, $0\le T-f(p)<1+1/(6\sqrt2)+cT^{-1/100}$ for all sufficiently large primes by Theorems~\ref{main} and~\ref{extreme}.
The distribution of $U+V$ assigns positive probability to every neighborhood of either endpoint of $[0,1+1/(6\sqrt2)]$, proving both limits.
\end{proof}

We now show that the proportion of arithmetic progressions in $\mathcal M(p)$ tends to zero along a set of primes of relative density one.
If $D(p)\le T^{199/400}$, then $2D(p)^2/f(p)=O(T^{-1/200})$ by Theorem~\ref{main}.
Thus for every $0<\varepsilon<1$ and every sufficiently large prime $p$ with $D(p)\le T^{199/400}$ we have $2D(p)^2/f(p)\le\varepsilon$.
By Corollary~\ref{distribution}, the primes with $2D(p)^2/f(p)\le\varepsilon$ have relative density $\varepsilon$, since the limiting distribution of $2D(p)^2/f(p)$ is uniform on $[0,1]$.
Letting $\varepsilon$ tend to zero, we conclude that the primes with $D(p)>T^{199/400}$ have relative density one.
For $D(p)>T^{199/400}$ we have $T^{99/200}=o(D(p))$ and $\log p=o(D(p))$ as $p\to\infty$.
Hence $\log|\mathcal M(p)|\sim 2\pi D(p)/\sqrt3$ by Theorem~\ref{extreme}.
Since the initial residue and the nonzero common difference determine a progression of length $f(p)$, the proportion of arithmetic progressions in $\mathcal M(p)$ is at most $p(p-1)/|\mathcal M(p)|=o(1)$ along this set of primes.

\section*{Acknowledgements}
This work is supported by the National Natural Science Foundation of China (Grant No.~12371335).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.


\begin{thebibliography}{99}
\bibitem{BK} V. Bergelson, G. Kolesnik, M. Madritsch, Y. Son and R. Tichy,
Uniform distribution of prime powers and sets of recurrence and van der Corput sets in $\Z^k$,
\emph{Israel J. Math.} \textbf{201} (2014), 729--760.

\bibitem{BG} J. Bourgain and M. Z. Garaev,
Kloosterman sums in residue rings,
\emph{Acta Arith.} \textbf{164} (2014), 43--64.

\bibitem{DF} J.-M. Deshouillers and G. A. Freiman,
On an additive problem of Erd\H os and Straus, 2,
\emph{Ast\'erisque} \textbf{258} (1999), 141--148.

\bibitem{DH} J. A. Dias da Silva and Y. O. Hamidoune,
Cyclic spaces for Grassmann derivatives and additive theory,
\emph{Bull. London Math. Soc.} \textbf{26} (1994), 140--146.

\bibitem{E} P. Erd\H os,
Sz\'amelm\'eleti megjegyz\'esek, III. N\'eh\'any addit\'iv sz\'amelm\'eleti probl\'em\'ar\'ol,
\emph{Mat. Lapok} \textbf{13} (1962), 28--38.

\bibitem{ES} P. Erd\H os and E. G. Straus,
Some number theoretic results,
\emph{Pacific J. Math.} \textbf{36} (1971), 635--646.

\bibitem{GHS} W. D. Gao, Q. H. Hou and W. A. Schmid,
On short zero-sum subsequences II,
\emph{Integers} \textbf{7} (2007), \#A21.

\bibitem{HR} G. H. Hardy and S. Ramanujan,
Asymptotic formulae in combinatory analysis,
\emph{Proc. London Math. Soc.} (2) \textbf{17} (1918), 75--115.

\bibitem{LS} V. F. Lev and I. D. Shkredov,
Small doubling in prime-order groups: From 2.4 to 2.6,
\emph{J. Number Theory} \textbf{217} (2020), 278--291.

\bibitem{NOOS} E. Nazarewicz, M. O'Brien, M. O'Neill and C. Staples,
Equality in Pollard's theorem on set addition of congruence classes,
\emph{Acta Arith.} \textbf{127} (2007), 1--15.

\bibitem{Pollard} J. M. Pollard,
A generalisation of the theorem of Cauchy and Davenport,
\emph{J. London Math. Soc.} (2) \textbf{8} (1974), 460--462.

\bibitem{Straus} E. G. Straus,
On a problem in combinatorial number theory,
\emph{J. Math. Sci.} \textbf{1} (1966), 77--80.

\bibitem{WY} G. Wang and W. Yang,
Sharp enumeration and growth of admissible sets of integers,
\href{https://arxiv.org/abs/2610.34372v4}{arXiv:2610.34372v4} (2026).
\end{thebibliography}
\end{document}